\documentclass[11pt,a4paper]{article}
\newcommand{\ContributorName}{Kazuki Matoya}
\usepackage{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\newcommand{\papertitle}{A Strongly Polynomial Las Vegas Algorithm for Weighted Matching in General Graphs}

\usepackage{booktabs,array,tabularx}
\usepackage{enumitem,needspace,caption,titlesec}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,fit}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={\ContributorName},pdftitle={\papertitle},pdfsubject={Correctness, operation counts and intermediate bit lengths verified in Lean 4},
    pdflang={en},
    pdfkeywords={weighted matching, strongly polynomial algorithms, blossom algorithm, duality, randomized algorithms, Lean 4}}
\setlist{itemsep=.18em,parsep=0pt,topsep=.4em,leftmargin=*}
\setlist[enumerate]{label=\arabic*.,leftmargin=1.9em}
\setlist[itemize]{leftmargin=1.55em}
\AddToHook{cmd/section/before}{\Needspace{6\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{4\baselineskip}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\makeatletter
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1\@addpunct{.}}\quad\ignorespaces}
\makeatother
\newcommand{\kw}[1]{\textbf{#1}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{\nolinkurl{Hexagon #1}}}
\newcommand{\sourcefile}[2]{\href{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/weighted-matching/#1}{\code{#2}}}
\newcommand{\wmfile}[2]{\href{https://github.com/tomabou/math/blob/1c6e41980bf1ffa188b5c19cb06f74e883855f9b/#1}{\code{#2}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\Rec}{\mathcal{R}}

\newcommand{\T}{\mathcal{T}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\pos}[1]{\left(#1\right)_{+}}
\newcommand{\Nbh}{\Gamma}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\colorlet{Ink}{black}
\colorlet{MainLine}{black}
\colorlet{AltLine}{black!78}
\colorlet{Slate}{black!84}
\colorlet{Hair}{black!46}
\colorlet{Pale}{black!6}
\colorlet{Shade}{black!18}
\newcommand{\algline}[3][0]{\par\noindent\makebox[1.65em][r]{\footnotesize #2}\hspace{1em}%
  \hspace*{#1em}\parbox[t]{\dimexpr\linewidth-2.76em-#1em\relax}{\raggedright\strut #3\strut}\par}
\newenvironment{algo}[1]{\par\medskip\noindent\begin{minipage}{\linewidth}
  \hrule height .8pt\smallskip\noindent\textbf{#1}\par\smallskip
  \hrule height .4pt\smallskip\small\setlength{\parskip}{.12em}}
  {\smallskip\hrule height .6pt\end{minipage}\par\medskip}
\newcommand{\MSTitle}{A Strongly Polynomial Las Vegas Algorithm for Weighted Matching in General Graphs}
\newcommand{\MSPaperTitle}{A Strongly Polynomial Las Vegas Algorithm for Weighted Matching in General Graphs}
\newcommand{\MSDisplayTitle}{A Strongly Polynomial Las Vegas Algorithm\\for Weighted Matching in General Graphs}
\newcommand{\MSShortTitle}{Weighted Matching in General Graphs}
\newcommand{\MSRecord}{Hexagon 2612.09194}
\newcommand{\MSRecordLink}{https://hexagonmath.org/2612.09194}
\newcommand{\MSBeforeDate}{Revision of \href{https://hexagonmath.org/2612.09194v2}{v2}\enspace\textperiodcentered\enspace }
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{app:verification}
\newcommand{\MSProofURL}{https://github.com/tomabou/math/tree/c3d168765d78454c491ab5cd581886c3f1e038ca/weighted-matching}
\newcommand{\MSProofID}{c3d168765d78}
\newcommand{\MSDeclaration}{GM.main}
\newcommand{\MSProofFile}{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/weighted-matching/GeneralMatching/Main.lean\#L37}
\newcommand{\MSTextWidth}{165.1mm}

\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}

\begin{document}
\maketitle
\begin{abstract}
A matching is a set of edges with no shared vertex. In a general graph with real edge weights, we find a maximum-weight matching. We also find a cheapest matching covering every vertex or report that none exists. For $n$ vertices, $m$ edges and fixed $\varepsilon>0$, our Las Vegas algorithm always gives exact answers. It uses $O_\varepsilon(1+mn^{1/2+\varepsilon})$ arithmetic and comparison operations in expectation and $O_\varepsilon(1+mn^{1+\varepsilon})$ in the worst case. On simple graphs with a perfect matching and $m=\Theta(n^2)$, Gabow's deterministic bound for minimum-cost perfect matching is $O(n^3)$. Our expected bound is $O_\varepsilon(n^{5/2+\varepsilon})$, below cubic for $\varepsilon<1/2$. To measure progress, we keep a graph of tight edges and track which vertices can be left unmatched without reducing the matching size. Lean 4 verifies correctness and both bounds.
\end{abstract}
\MSGuide{Section~\ref{sec:model} states the guarantees, Section~\ref{sec:bits} bounds rational bit lengths and Appendix~\ref{app:verification} identifies the Lean declarations.}

\section{Introduction}\label{sec:intro}
Can a strongly polynomial algorithm for weighted matching in general graphs come close to \(m\sqrt n\) operations? Consider minimum-cost perfect matching on \(n\) vertices and \(m\) edges. Gabow~\cite{gabow} handles arbitrary real weights in deterministic \(O(nm+n^2\log n)\) time. For integer weights of magnitude at most \(W\), the scaling algorithm of Duan, Pettie and Su~\cite{dps} takes \(O(m\sqrt n\log(nW))\) time. For polynomially bounded \(W\) this is \(O(m\sqrt n\log n)\), but the number of scales grows with the bit length of \(W\).

\lead{Main result}
We approach \(m\sqrt n\) in expectation for arbitrary real weights. For every fixed \(\eps>0\), Theorem~\ref{thm:main} gives a Las Vegas algorithm whose total operation count \(T\), including preprocessing and recovery, satisfies
\begin{equation}\label{eq:rates}
  \E T \le C_\eps (1+mn^{1/2+\eps}),\qquad
  T \le C_\eps (1+mn^{1+\eps}).
\end{equation}
Every run terminates with an exact answer. For each fixed input we average over the internal random bits. If \(0<\eps<1/2\), the expected bound is \(o(mn)\) on simple graphs admitting a perfect matching. This improves on Gabow's bound in expectation.

\lead{Strong polynomiality}
The two requirements are distinct. Even the worst-case operation count is independent of weight magnitudes and gaps between solution costs. On rational inputs we also bound the binary lengths of all intermediate numbers by a polynomial in the input length. The second claim needs a separate argument. Starting from \(2\), just \(k\) squarings produce a number with \(2^k+1\) bits. Section~\ref{sec:bits} controls both numerator and denominator growth through repeated price updates and the transportation subroutine.

\lead{Why arbitrary real weights?}
In the undirected Chinese postman problem~\cite{postman}, a vehicle must traverse every road in a connected network of nonnegative lengths and return to its starting point. The extra traversals pair the odd-degree junctions by paths, possibly with additional cycles. Conversely, duplicating shortest paths for any such pairing makes all degrees even. The minimum extra length is thus the cost of a cheapest perfect matching on the odd junctions. Any two junctions can be paired, and even very close sums of distances can determine which route is optimal.

\subsection{Certifying existence and optimality}
\lead{When the graph has two sides}
In a bipartite graph with sides of equal size, a perfect matching exists if every subset of the left side has at least as many neighbors as members. This is Hall's theorem~\cite{hall}. With costs, we would also like a certificate that no cheaper assignment exists. Vertex prices, familiar from the Hungarian method~\cite{kuhn}, provide one. If \(y_u+y_v\le c_{uv}\) on every edge, summing over any perfect matching gives a lower bound of \(\sum_v y_v\) on its cost. An edge attaining equality is \emph{tight}. A perfect matching of tight edges attains the bound.

\lead{Where odd sets enter}
In any graph, delete a vertex set \(S\). Each odd component of the remaining graph must send at least one edge of a perfect matching to \(S\). There can therefore be at most \(|S|\) such components. Tutte's theorem~\cite{tutte} says that this condition for every \(S\) also suffices. The same parity constraint enters the cost certificate.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 vertex/.style={circle,inner sep=0pt,minimum size=4.5pt,fill=Ink},
 base/.style={line width=.73pt,draw=Slate}, chosen/.style={line width=1.8pt,draw=MainLine},
 label/.style={font=\small,text=Ink},note/.style={font=\small,text=Slate}]
\foreach \dx/\name in {0/L,5.25/M} {
 \begin{scope}[xshift=\dx cm]
  \coordinate (a\name) at (-1.68,0.75);
  \coordinate (b\name) at (-1.68,-0.75);
  \coordinate (u\name) at (-0.46,0);
  \coordinate (v\name) at (0.46,0);
  \coordinate (c\name) at (1.68,0.75);
  \coordinate (d\name) at (1.68,-0.75);
  \draw[base,Hair] (a\name)--(b\name)--(u\name)--cycle (v\name)--(c\name)--(d\name)--cycle (u\name)--(v\name);
 \end{scope}
}
\draw[chosen,dashed] (aL)--(bL)--(uL)--cycle (vL)--(cL)--(dL)--cycle;
\draw[chosen] (aM)--(bM) (uM)--(vM) (cM)--(dM);
\foreach \v in {a,b,c,d,u,v} \foreach \s in {L,M} \node[vertex] at (\v\s) {};
\node[note] at (-1.27,0) {$\frac12$};
\node[note] at (1.27,0) {$\frac12$};
\node[note,above] at (0,0) {$0$};
\node[note,above,text=AltLine] at (5.25,0) {$c$};
\draw[chosen] (9.2,0)--(11.2,0) node[pos=.5,above,note,text=AltLine] {$c$};
\foreach \x/\v in {9.2/U,11.2/V}{
  \draw[base,MainLine,fill=Pale] (\x,0) circle (.42);
  \node[text=Ink] at (\x,0) {$\v$};
  \node[note] at (\x,.72) {$c/2$};
}
\node[label] at (0,-1.17) {Degree equations};
\node[label] at (5.25,-1.17) {Perfect matching};
\node[label] at (10.2,-1.17) {Odd-set prices};
\end{tikzpicture}
\caption{Two triangles. On the left, dashed edges carry \(1/2\) and the bridge carries zero. Bold edges form the matching in the middle. The two prices on the right sum to its cost.}\label{fig:triangles}
\end{figure}

In Figure~\ref{fig:triangles}, internal edges of both triangles cost zero and the unique bridge costs \(c>0\). Every perfect matching uses the bridge. Yet putting \(1/2\) on each of the six internal edges gives incident sum one at every vertex at total cost zero. Summing the vertex-price inequalities with these coefficients forces \(\sum_v y_v\le0\). No choice of vertex prices alone can certify the optimum \(c\).

Write \(E(U)\) for the edges inside \(U\) and \(\delta(U)\) for those with exactly one end in \(U\). Every perfect matching \(X\) satisfies
\[
                  |U|=2|X\cap E(U)|+|X\cap\delta(U)|.
\]
Hence \(|X\cap\delta(U)|\ge1\) when \(|U|\) is odd. Give this inequality price \(c/2\) for each triangle. The bridge crosses both cuts, so the lower bound becomes exactly \(c\). Each triangle can also be contracted to a single vertex. Once the bridge endpoint is known, the two remaining vertices can be paired. The same odd sets help construct the solution and certify its cost.

More generally, give singletons and selected odd sets prices \(y_U\), nonnegative except on singletons. If every edge has nonnegative slack \(s_e=c_e-\sum_{U:e\in\delta(U)}y_U\), then for a perfect matching \(X\),
\[
 c(X)-\sum_U y_U
   = \sum_{e\in X}s_e+\sum_U y_U\bigl(|X\cap\delta(U)|-1\bigr)\ge0 .
\]
To make the gap zero, use only tight edges and cross every positively priced odd set exactly once. The forest in Section~\ref{sec:record} is designed to meet both requirements.

By Edmonds' polytope theorem~\cite{edmondsPoly}, nonnegativity, the degree equations and all odd-cut inequalities describe the convex hull of perfect matchings. There are exponentially many candidate sets. Even with auxiliary variables, a linear extended formulation of this entire polytope for the complete graph of even order needs exponentially many inequalities~\cite{roth}. For a \emph{particular} cost vector, however, an optimality certificate can be supported on a family of nested or disjoint odd sets stored in a forest. This distinction underlies Edmonds' blossom contraction~\cite{edmondsPaths} and the update in this paper.

\subsection{Search counts and weight precision}
\lead{Path length measures progress for cardinality}
An augmenting path connects two exposed vertices and alternates between unselected and selected edges. Flipping the choices increases the size by one. Conversely, if a larger matching exists, there is an augmenting path~\cite{berge}. If the gap to a maximum-cardinality matching is \(r\) edges, the symmetric difference decomposes into paths and cycles containing at least \(r\) vertex-disjoint augmenting paths. A shortest augmenting path of length \(\ell\) thus gives
\[
                         r(\ell+1)\le n .
\]
Once all augmenting paths of length at most \(\sqrt n\) have been eliminated, at most \(\sqrt n\) further augmentations suffice. Processing short paths in batches is central to Hopcroft and Karp's bipartite algorithm~\cite{hk} and Micali and Vazirani's \(O(m\sqrt n)\) general-graph algorithm~\cite{mv}. Recent preprints by Li, Li and Zhang~\cite{llz} and Liu~\cite{liu} report \(n^{2+o(1)}\) and \((m+n+2)^{1+o(1)}\) time, respectively, for cardinality matching in general graphs.

\lead{What changes with weights}
Give a four-cycle successive costs \(0,1,3+\tau,2\), where \(0<|\tau|<1\). Its two perfect matchings cost \(3+\tau\) and \(3\). Changing the sign of \(\tau\) reverses their order while preserving both cardinalities and the strict order of all edge costs. Replacing costs by ranks loses this distinction, and rounding to a fixed precision can erase an arbitrarily small gap. Moreover, exchanging one perfect matching for the other takes place on an alternating cycle. Absence of augmenting paths alone cannot certify minimum cost.

With integer costs, any positive gap between solutions is at least one. This fact allows approximate dual bounds to certify exact optimality. For example, a perfect matching within less than one unit of a lower bound is optimal. Integer scaling refines the costs from the leading bits down and controls the error at each scale. For rational weights, one can preserve the order of matching costs by applying Frank and Tardos' weight reduction~\cite{ft} to differences of matching incidence vectors, each of \(\ell_1\) norm at most \(n\). The general bit-length guarantee also depends polynomially on the number of edges. Combining that guarantee with bit scaling alone does not yield the expected bound in~\eqref{eq:rates}.

\lead{A different measure of progress}
Tight edges can appear and disappear as prices move. The length of a current augmenting path gives little information about the number of future price changes. We record a subset of the tight edges and ask \emph{which vertices may be exposed while maintaining maximum cardinality in the record}. Section~\ref{sec:overview} uses this freedom to bound the number of updates until the deficiency halves.

\subsection{Comparison of operation bounds}
Table~\ref{tab:bounds} compares algorithms on simple graphs admitting a perfect matching. Theorem~\ref{thm:main} also covers parallel edges, isolated vertices and infeasibility.
\begin{table}[htbp]
\centering\small
\caption{Minimum-cost perfect matching on simple graphs admitting a perfect matching, in each paper's model. \(W\ge1\) bounds integer weight magnitudes, \(\omega\) is a matrix multiplication exponent and \(\widetilde O\) suppresses polylogarithmic factors.}
\label{tab:bounds}
\setlength{\tabcolsep}{3.4pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
\kw{Method} & \kw{Weights} & \kw{Time or operations} & \kw{Guarantee} \\
\midrule
Gabow~\cite{gabow} & real & \(O(nm+n^2\log n)\) & deterministic \\
Theorem~\ref{thm:main} & real & \(O_\eps(1+mn^{1/2+\eps})\) & expected \\
Same program & real & \(O_\eps(1+mn^{1+\eps})\) & every tape \\
\midrule
Gabow--Tarjan~\cite{gt} & integer & \(O(m\sqrt{n\alpha(m,n)\log n}\log(nW))\) & deterministic \\
Duan--Pettie--Su~\cite{dps} & integer & \(O(m\sqrt n\log(nW))\) & deterministic \\
Cygan--Gabow--Sankowski~\cite{cgs} & integer & \(\widetilde O(W n^\omega)\) & high probability \\
\bottomrule
\end{tabular*}
\end{table}

\lead{Arbitrary real weights}
Gabow~\cite{gabow} maintains minimum slacks through blossom contractions and expansions. Starting from the empty matching, the algorithm performs \(n/2\) augmentations at \(O(m+n\log n)\) time each. Our simultaneous updates leave \(O(\sqrt n)\) individual augmentations in expectation. For \(m=\Theta(n)\), this gives expected \(O_\eps(n^{3/2+\eps})\) operations compared with \(O(n^2\log n)\) deterministic time. For \(m=\Theta(n^2)\) the bounds are expected \(O_\eps(n^{5/2+\eps})\) and deterministic \(O(n^3)\). The all-tapes bound gives no such improvement.

\lead{Integer weights}
Gabow and Tarjan~\cite{gt} and Duan, Pettie and Su~\cite{dps} bound the work per scale. Here \(\alpha\) is the inverse Ackermann function. Adding \(W\) to each cost moves the range to \([0,2W]\) and preserves the order of perfect matchings, all of the same size. For \(W=n^{O(1)}\), Duan et al.'s \(O(m\sqrt n\log n)\) is asymptotically smaller than \(mn^{1/2+\eps}\) for every fixed \(\eps>0\). On dense graphs with \(W=O(1)\), the polynomial determinant method of Cygan, Gabow and Sankowski~\cite{cgs} benefits from \(\omega<5/2\)~\cite{omega}. At \(W=2^n\) the scaling factor \(\log(nW)\) is \(\Theta(n)\). Our bound is uniform in \(W\) and also covers nonintegral costs.

\subsection{Related work and scope}
\lead{Bipartite matching and minimum-cost flow}
With unit supplies on the left and unit demands on the right, integral bipartite flows are perfect matchings. Almost-linear time minimum-cost flow~\cite{chen} applies to polynomially bounded integer data. For arbitrary real weights and bipartite graphs, the deterministic algorithms of~\cite{matoyaFirst,matoya} solve the same two optimization problems in \(O(1+m\sqrt n)\) and \(O_\eta(1+m^{1+\eta})\) operations, respectively, for each fixed \(\eta>0\). Both also bound intermediate bit lengths on rational inputs. These guarantees remain useful on bipartite inputs. Theorem~\ref{thm:main} allows odd cycles and gives separate expected and worst-case bounds.

We use directed transportation twice in a successful update. Two signed copies of each price variable allow the first call to choose new prices. The second chooses which marks to retain. Odd sets remain in the original graph. Appendix~\ref{app:transport} adapts binary isolation from~\cite{matoya} to integral balances. We use the dynamic routines and arithmetic invariants of its Lean library~\cite{wmcode}. We must also bound growth across successive calls, since their outputs determine later costs.

\lead{Choosing odd sets and breaking ties}
Chandrasekaran, V\'egh and Vempala~\cite{cvv} select blossom inequalities using odd cycles in a half-integral support and dual values. Their cutting-plane method takes \(O(n\log n)\) iterations, each involving a linear program, a different measure from the times in Table~\ref{tab:bounds}. Here each component of the record must have at most one cycle, which must be odd. The isolation lemma of Mulmuley, Vazirani and Vazirani~\cite{mvv} gives a unique optimum. Svensson and Tarnawski~\cite{st} control cycles surviving on optimal faces in parallel matching. We use auxiliary costs for a single update and test the resulting graph directly. The original objective may have arbitrarily many optima.

\lead{Formal verification and implementation}
Abdulaziz and Mehlhorn~\cite{am} verified blossom shrinking in Isabelle/HOL. Abdulaziz, Ammer and Madlener~\cite{aam} formalized the Hungarian algorithm. Here \code{GM.main} links the output, operation count and intermediate values of one execution. Blossom VI~\cite{blossomVI}, a successor to Blossom V~\cite{blossomV}, also maximizes cardinality on tight edges. Practical performance depends on constants and input distributions~\cite{experiments}.

\section{Algorithm overview and key ideas}\label{sec:overview}
A price change can be arbitrarily small. We bound the number of changes by counting exposed roots in the graph of tight edges we maintain. On a normalized graph with \(N\) vertices, \(O(N/k)\) successful updates suffice to reduce their number from \(k\) to at most \(k/2\). At \(k\le\sqrt N\) we switch to individual augmentations. A forest of odd sets lets us finish even if an update fails its structural test. Integer marks on the roots measure progress between successive halvings.

\subsection{One procedure for two objectives}
Write \(c_e\) for the input values and put \(B=1+2\sum_e|c_e|\). Maximizing the score \(B-c_e\) per selected edge gives priority to cardinality and then to lower cost. Checking whether the result covers all vertices settles feasibility for the perfect problem. Using the score \(c_e\) itself solves the unrestricted maximum-weight problem.

For either score, take two copies of the graph and join corresponding vertices at zero cost. Negate the scores inside each copy to obtain costs. Vertices left over by a matching can be paired across the copies, and the joining edges alone give a perfect matching. Hence the rest of the algorithm minimizes cost on an instance \emph{known to admit a perfect matching}. Section~\ref{sec:reduction} explains why reading one side suffices to recover an answer and how to handle isolated vertices. Write \(N,M\) for the resulting numbers of vertices and edges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 stage/.style={draw=Slate,line width=.6pt,align=center,
    font=\small,text=Ink,minimum height=1.02cm,inner xsep=4pt,inner ysep=3pt},
 route/.style={line width=.85pt,draw=MainLine,-{Stealth[length=2mm]}},
 note/.style={font=\footnotesize,text=MainLine,fill=white,inner sep=1.4pt,align=center}]
\node[stage,minimum width=3.55cm] (N) at (0,0) {Two choices of score\\[-1pt]\(B-c_e\,\), \(\,c_e\)};
\node[stage,draw=MainLine,fill=Pale,minimum width=4.25cm] (S) at (5.38,0) {Accepted forest and record\\[-1pt]\(\smash{k,\,d,\,t}\)};
\node[stage,minimum width=3.55cm] (F) at (10.76,0) {Deterministic searches\\[-1pt]\(d\gets d-2\)};
\node[stage,minimum width=3.55cm] (T) at (0,-2.27) {Joint price update\\[-1pt]Transport 1};
\node[stage,minimum width=4.25cm] (C) at (5.38,-2.27) {Test the new record\\[-1pt]Tree or one odd cycle};
\node[stage,minimum width=3.55cm] (O) at (10.76,-2.27) {Expand and recover\\[-1pt]Return input edges};
\draw[route] (N)--(S);
\draw[route] (S)--node[note,above] {\(k^2\le N\)} (F);
\draw[route] (F)--node[note,right] {\(d=0\)} (O);
\draw[route] (S.south west) -- ++(-.48,-.56) -| node[note,pos=.23] {\(k^2>N\)} (T.north);
\draw[route] (T)--(C);
\draw[route] (C.north)--node[note,right] {Pass, transport 2\\[-1pt]Retain marks and accept} (S.south);
\draw[route,dashed,draw=AltLine] (C.south) -- ++(0,-.68) -| node[note,pos=.21,text=AltLine] {Reject and use the previous state} (13.11,0) -- (F.east);
\end{tikzpicture}
\caption{Each choice of score uses the same procedure. The deficiency starts a phase at \(k\) and currently equals \(d\). The vector \(t\) records the marks. Rejection ends the update loop for this call.}\label{fig:overview}
\end{figure}

\subsection{What must be saved to finish at any time?}
Replace a triangle in Figure~\ref{fig:triangles} by a contracted odd cycle. Once an external edge enters, removing its endpoint leaves a path on an even number of vertices, which we can pair in order. The argument recurses if each vertex itself represents a smaller odd cycle. We keep the contraction history in a forest and call the outermost sets \emph{roots}. When the roots are paired, we can expand their interiors.

The saved prices satisfy the dual constraints on every input edge. Each designated cycle in the forest keeps the tight edges needed for expansion. Between roots we record a subset of the tight edges in a graph \(\T\). Its \emph{deficiency} \(d\) is the number of roots left exposed by a maximum-cardinality matching of \(\T\). It can be positive even though the underlying graph admits a perfect matching. At \(d=0\), expansion gives a matching whose cost equals the dual lower bound. For \(d>0\), deterministic searches using edges both inside and outside the record can finish from the recorded partial solution, reducing the number exposed by two at a time.

\Needspace{10\baselineskip}
\subsection{Two transportation problems per successful update}
\lead{The first chooses prices}
Raising several root prices at once makes the two ends of an edge compete for slack. We jointly choose increases at roots and allowed decreases at nodes of the forest, keeping every external slack nonnegative. An increase at a root that already has many marks receives a smaller coefficient in the objective. Each edge constraint involves a \emph{sum} of price changes. Two signed copies of each variable convert these sums into \emph{differences} of prices on directed arcs. In the resulting transportation problem, optimal prices give the update, while the optimal flow certifies how much room the tight edges leave for assignments. Section~\ref{sec:update} gives this reduction.

\lead{The second chooses marks}
As roots merge or open, we may be unable to preserve all previous marks. Once the updated record passes a structural test, we keep as many of the old and proposed marks as possible. The transportation problem in Section~\ref{sec:selection} charges one unit for each discarded mark. A cut expressing the minimum cost lets us bound the unavoidable loss in terms of the change in deficiency. This is where the two uses of transportation come together.

\subsection{Progress at unchanged cardinality}
Consider four roots \(a,b,c,u\). If the only recorded edge is \(ab\), the only roots that a maximum-cardinality matching can expose are \(c,u\). Adding \(bc\) leaves the maximum size at one but lets us expose \(a\) in place of \(c\). Exposing both \(a\) and \(c\) would reduce the size to zero. Listing the individually exposable roots misses this competition.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 covered/.style={circle,draw=MainLine,fill=MainLine,minimum size=4.7pt,inner sep=0pt},
 free/.style={circle,draw=AltLine,fill=white,minimum size=6pt,line width=1.05pt,inner sep=0pt},
 lbl/.style={font=\small,text=Ink},
 top/.style={font=\small,text=MainLine}]
\foreach \off/\tag in {0/L,5.15/M,10.3/R}{
 \begin{scope}[xshift=\off cm]
  \foreach \x/\name in {0/a,1.03/b,2.06/c,3.09/u}{
    \coordinate (\name\tag) at (\x,0);
    \node[lbl] at (\x,-.39) {\(\name\)};
  }
 \end{scope}
}
\draw[line width=.9pt,draw=Hair] (aM)--(cM) (aR)--(cR);
\draw[MainLine,line width=1.85pt] (aL)--(bL) (aM)--(bM) (bR)--(cR);
\foreach \v in {aL,bL,aM,bM,bR,cR} \node[covered] at (\v) {};
\foreach \v in {cL,uL,cM,uM,aR,uR} \node[free] at (\v) {};
\node[top] at (1.545,.6) {Single edge};
\node[top] at (6.695,.6) {Path with \(ab\) chosen};
\node[top] at (11.845,.6) {Path with \(bc\) chosen};
\draw[Hair] (4.12,-.6)--(4.12,.82);
\end{tikzpicture}
\caption{The bold matching has maximum cardinality in each panel. The open circles are the two exposed roots. The middle and right panels use the same record.}\label{fig:freedom}
\end{figure}

Imagine choosing \(L\) maximum-cardinality matchings of the same record, with repetitions allowed. Placing \(t_v\) marks on a root \(v\) means that the matchings can be chosen to expose \(v\) at least \(t_v\) times, simultaneously for all roots. On the path in Figure~\ref{fig:freedom}, choosing \(ab\) on \(j\) occasions and \(bc\) on the other \(L-j\) exposes \(a\) on \(L-j\) occasions and \(c\) on \(j\). The two requirements are compatible exactly when \(t_a+t_c\le L\). The Hall inequalities in~\eqref{eq:room} generalize this calculation. The program never needs to construct the \(L\) matchings.

\lead{How much room remains in a phase?}
Start a phase with \(d=k\), fix \(L=\ceil{64N/k}\) and clear the marks. The phase ends when \(d\le k/2\). The total number \(t_*=\sum_v t_v\) of marks cannot exceed the \(Ld\) available exposures. Thus
\[
                         \Psi=Ld-t_*
\]
is nonnegative. Suppose a successful update adds \(I\) marks and then discards \(D_{\rm loss}\). Use primes for the new values before any reset. The two estimates in Section~\ref{sec:progress} give
\[
 I>k/8,\qquad D_{\rm loss}\le L(d-d')
 \quad\Longrightarrow\quad
 \Psi-\Psi'=L(d-d')+I-D_{\rm loss}> k/8 .
\]
At \(d'=d\) no mark can be lost. When \(d'<d\), the drop in deficiency pays for every loss. Initially \(\Psi=Lk\le65N\), so a phase takes \(O(N/k)\) successful updates. The numerical distance traveled by the prices never enters this estimate.

\Needspace{10\baselineskip}
\subsection{The square-root threshold and the role of randomness}
Suppose first that all tests succeed. Switch to deterministic searches at the first phase boundary with deficiency at most \(h_0\ge1\). Each new phase starts with at most half the preceding value of \(k\). Summing \(N/k\) backwards from the last active phase gives a geometric series. We obtain
\[
 \underbrace{O(N/h_0)}_{\text{joint updates}}
       \;+\; \underbrace{O(h_0)}_{\text{remaining augmentations}} .
\]
We have a common operation bound for one trial and one augmentation. Choosing \(h_0=\sqrt N\) balances the two terms. The actual procedure tests the integer inequality \(k^2\le N\) at a phase boundary.

\lead{What the test checks}
If every component of the record is a tree or has just one cycle of odd length, peeling leaves and examining the remaining cycles gives both \(d\) and the decomposition needed to assign marks. With arbitrary ties, keeping all tight edges can destroy this property. For a single trial, we add a random second coordinate to the costs and compare pairs lexicographically. The auxiliary order acts only in a tie and never overrides a strict comparison of original costs.

\lead{Rejection changes the search count}
On a failed test, discard the proposed changes and end the update loop in the preceding state. Up to \(N/2\) augmentations may now be needed, but every random tape still leads to a finite computation and an optimum. Section~\ref{sec:isolation} bounds the probability of rejection at any trial by \(1/N\) for \(N>0\), even conditional on the entire past. Thus each trial contributes at most \(O(1)\) additional searches in expectation, for an expected \(O(\sqrt N)\) overall.

Finally, \(O_\eps(1+M^{1+\eps/2})\) operations suffice for one trial or one search. After merging parallel edges we have \(M\le N^2\), so \(M^{\eps/2}\le N^\eps\). This accounts for the extra exponent alongside \(\sqrt N\). Section~\ref{sec:bounds} includes the cost of reading the random table and both reductions in deriving~\eqref{eq:rates}.

\lead{What happens to the prices}
Halving a price adds at most one bit to its denominator. Sums of prices can keep a common denominator. The difficulty is to preserve such control when the transportation algorithm also multiplies and divides. Section~\ref{sec:bits} assigns different denominator bounds to different roles in the computation and checks that every loop preserves these roles.

\subsection{The first trial on two graphs}
Consider the six vertices of Figure~\ref{fig:triangles} and a four-cycle of zero cost, each supplied directly as a normalized input. Initially every vertex is a root, all prices are zero and the record is empty. Suppose every edge happens to receive the same second coordinate \(2\) in the first trial. Setting each vertex price to \((0,1)\) makes every zero-cost edge tight. The examples at the ends of Sections~\ref{sec:progress} and~\ref{sec:isolation} show why this update is optimal and why every optimal update yields the same tight edges.

\begin{table}[htbp]
\centering\small
\caption{Two outcomes with the same auxiliary edge labels. The last two columns count exposed roots in the saved state and subsequent augmentations.}
\label{tab:trials}
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llccc@{}}
\toprule
\kw{Normalized input} &
\kw{Candidate record} &
\kw{Test} &
\kw{Saved \(d\)} &
\kw{Augmentations} \\
\midrule
Triangles with a bridge & Two odd cycles & Pass & \(2\) & \(1\) \\
Zero-cost four-cycle & One even cycle & Reject & \(4\) & \(2\) \\
\bottomrule
\end{tabular*}
\end{table}

For the triangles, one edge per cycle reduces the deficiency from six to two. The next phase has \(k^2=4\le6\), and the final augmentation uses the bridge. The four-cycle fails the test even though it already contains a tight perfect matching. The test asks whether the record has the structure needed for further joint updates. Starting from the empty record, two augmentations still produce a perfect matching of cost zero.

\clearpage

\section{The theorem and algorithm}\label{sec:model}
\subsection{Input, output and order of quantifiers}
The input \(G\) consists of a vertex count \(n\ge0\) and a list of \(m\) edge records \((i,u,v,c_e)\). Identifiers \(i\) are distinct natural numbers and can be list positions. The endpoints satisfy \(0\le u,v<n\), and \(c_e\in\R\). A matching is a selection of input records whose combined list of endpoints has no repetitions. It is perfect if all vertices occur. In particular a loop cannot be selected. Parallel edges, negative weights, ties and isolated vertices are allowed. Write \(c(X)=\sum_{e\in X}c_e\).

\begin{theorem}[\code{GM.main}]\label{thm:main}
For every real \(\eps>0\) there exist parameters \(p,H\) and constants \(C_\eps>0\), \(K_\eps\in\N_{>0}\) such that the program \(\mathcal P=\code{GM.program}\ p\ H\) satisfies the following for every input \(G\). For all pairs of bit streams \(a,b\colon\N\to\{0,1\}\) and every initial workspace \(s\), there are an output \(Y=(Y_{\rm p},Y_{\rm w})\), a final workspace \(s'\) and a natural number \(T\) with
\[
    \operatorname{run}(\mathcal P,G,(s,a,b))=((Y,(s',a,b)),T).
\]
\begin{enumerate}
\item \(Y_{\rm p}=\code{none}\) if and only if there is no perfect matching. Otherwise \(Y_{\rm p}=\code{some}\ X\), where \(X\) minimizes \(c(X)\) among perfect matchings.
\item \(Y_{\rm w}\) maximizes \(c(Y_{\rm w})\) over all matchings, including the empty one.
\item \(T\le C_\eps(1+mn^{1+\eps})\) and \(T^{10}\le K_\eps(m+1)^{21}\). The numerical trace has length at most \(3T\). It and \((Y,T)\) depend only on \(G\) and two finite prefixes of lengths determined by \(G\). Averaging uniformly over prefix pairs gives \(\E T\le C_\eps(1+mn^{1/2+\eps})\).
\item On rational inputs of length \(B_{\rm in}\), the trace is a list \(Z\) of rationals embedded in \(\R\). With bit lengths as in Section~\ref{sec:bits}, every \(q\) in \(Z\) satisfies \(\lambda(q)\le K_\eps(B_{\rm in}+1)^{19}\) and \(\sum_{q\in Z}\lambda(q)\le K_\eps(B_{\rm in}+1)^{21}\), counting repetitions. The exact rational output has length at most \(4B_{\rm in}\).
\end{enumerate}
\end{theorem}

For \(n=m=0\) the empty matching is perfect, so the first component is \(\code{some}\ \varnothing\). For \(n>0,m=0\) it is \(\code{none}\). The vertex count alone distinguishes these cases. The theorem fixes \(\eps\) before choosing a program. It does not give \(\eps=0\) or one program that decreases \(\eps\) with the input size.

\subsection{How operations are counted}\label{sec:cost}
The language \code{WM.Machine.Code} describes pure computations. Its extension \code{WM.Machine.Cmd} also accesses storage~\cite{wmcode}. Elementary steps include real arithmetic, zero tests, comparisons, natural-number index arithmetic, Boolean operations, reference projections and single-cell construction and inspection. Division costs two operations including the zero test. Pairs and list cells store references. An array access acts on one element, with a read costing two operations and a write five including reference manipulation. Pairs of reals are ordered lexicographically, examining the second coordinate on a tie. Arithmetic on them is componentwise.

An evaluator follows the syntax to produce the value and its charge together. For example, if the pure programs \(P,Q\) have \(\operatorname{run}(P,x)=(y,t)\) and \(\operatorname{run}(Q,y)=(z,u)\), then
\[
 \operatorname{run}(\operatorname{seq}(P,Q),x)=(z,t+u+1).
\]
Stateful composition has additive charge three for its state handling. A branch evaluates its test and the selected arm. A pure list scan whose successive body costs are \(t_i\) has scanning cost \(1+\sum_i(6+t_i)\). Each pass of a bounded loop also pays for control and counter operations. There is no instruction for applying an arbitrary function in one step or setting an arbitrary charge. Theorems \code{Code.value} and \code{Cmd.value} prove agreement with the mathematical functions indexing the types.

For example, project a real pair \((u,v)\) to its two entries, rebuild the pair, and compose with addition. The two projections, the pairing, the composition and the addition give \((u+v,5)\). Applying the addition primitive directly to the original pair yields \((u+v,1)\). Both programs have the same mathematical function as their type index. Their syntax determines the different charges.

Finite sets, witnesses of maximal cardinality, cuts and slope classes used below occur in proofs. The program uses scans, arrays, binary trees and scalar operations. For example, updating a tree of depth \(h\) rebuilds one path and recomputes each summary from the two children in a constant number of steps, costing \(O(h+1)\). The instruction set provides no whole-vector comparison, packed bulk operation on a large integer, set operation or graph search.

\subsection{Reduction to perfect matching}\label{sec:reduction}
Compute \(B=1+2\sum_e |c_e|\). Run unrestricted maximization first with scores \(B-c_e\) and then with scores \(c_e\). In the first problem the cost difference between any two matchings has magnitude less than \(B\). A matching with more edges always wins, and among matchings of equal size lower cost wins. Testing \(2|X|=n\) on the resulting matching \(X\) therefore decides feasibility and recovers a minimum-cost perfect matching whenever one exists.

For either score \(s_e\), assign consecutive numbers to the vertices appearing in the input list. Duplicate the graph, omitting loops, with costs \(-s_e\) in both copies. Join each vertex to its duplicate by a zero-cost edge. The joining edges alone form a perfect matching. Restricting any perfect matching to the two sides gives two matchings of the input. If \(s^*\) is the optimal input score, the cost is at least \(-2s^*\). Equality is attained by using the same optimum twice and joining the remaining pairs. Thus either side of \emph{any} optimal perfect matching yields an input optimum.

Order each pair of endpoints and keep one minimum-cost edge and its identifier per pair. Three scans suffice. Initialize the touched addresses \(uN+v\), improve the entries in reverse order, and extract the winners. Saved identifiers recover the original records even when parallel edges were listed in opposite orders. Write \(N,M\) for the normalized sizes of either instance. At most \(2m\) vertices occur, and the joining edges cover the new vertices in pairs. Thus
\begin{equation}\label{eq:normal}
   N\le 2n,\qquad N\le 2M,\qquad M\le 4m,\qquad M\le N^2 .
\end{equation}
Renumbering also initializes only cells that will be used. No scan over all vertices or all addresses is needed. The two reductions and projections, the score computation and the size test together cost \(O(1+m)\).

\subsection{The normalized algorithm}\label{sec:schedule}
A state stores a forest of odd sets, prices, a record of tight edges between roots and marks. Let \(d\) be the number of roots exposed by a maximum-cardinality matching of the record, and let \(k\) be its value at the start of a phase. Section~\ref{sec:record} shows how to compute \(d\). It is even since \(N\) is even and every root contains an odd number of leaves. Set
\begin{equation}\label{eq:table}
 \begin{aligned}
 F&=\floor{\frac{1072N}{\floor{\sqrt N}+1}}+1,&
 D&=2N+M,\\
 \ell&=12+\ceil{\log_2(M+N+2)},&
 R&=2^\ell,\qquad b_0=40\ell .
 \end{aligned}
\end{equation}

\begin{algo}{Algorithm 1 \quad Minimum-cost perfect matching after normalization}
\algline{1}{Read \(F\) rows of \(D\) words of \(b_0\) bits each, one bit at a time.}
\algline{2}{Start with leaves, empty record and no marks. Set \(k\gets N,\ d\gets N\). Clear the rejection flag.}
\algline{3}{\kw{For each row} in order, perform the following steps.}
\algline[1]{4}{If rejected or \(k^2\le N\), pass to the next row without changing the state.}
\algline[1]{5}{Set \(L\gets\ceil{64N/k}\). Try a price and record update using this row.}
\algline[1]{6}{On test failure keep the old state and set the rejection flag.}
\algline[1]{7}{On success accept the new state and set \(d\gets d'\). If \(2d\le k\), set \(k\gets d\) and clear the marks.}
\algline{8}{Construct a tight matching of roots from the current record.}
\algline{9}{Remove two exposures per search until none remain. Expand the forest and return the result.}
\end{algo}

Line 4 tests the phase's starting value \(k\). Line 6 discards only the tentative update. This lets us establish correctness on every path before estimating probabilities. Each search in line 9 is the deterministic procedure of Appendix~\ref{app:search}. When \(N=0\), \(D=0\) and line 5 is skipped. The answer is empty.

\section{Odd sets and the freedom to expose roots}\label{sec:record}
\subsection{Expanding a solution on tight edges}
Maintain a rooted forest with the \(N\) normalized vertices as leaves. Identify a node \(i\) with its leaf set and write \(|i|\) for its size. Each internal node has an odd number of children, at least three. An odd cycle through these children is specified by identifiers of original edges joining consecutive children. Each node is an odd set. With \(a\) internal nodes and \(r\) roots we have \(3a\le N+a-r\), so there are at most \(2N\) nodes. Write \(\delta(i)\) for edges with exactly one endpoint in \(i\). Leaf prices are free and internal prices are nonnegative. Maintain nonnegative slack
\begin{equation}\label{eq:slack}
 s_e=c_e-\sum_{i:\ e\in\delta(i)} y_i \ \ge 0 .
\end{equation}
Call an edge tight at equality. All designated cycle edges are tight. Record a subset of the tight edges between distinct roots in a multigraph \(\T\) on the roots. Every connected component must be a tree or have exactly one cycle of odd length. Two parallel edges form a cycle of length two. Initially every leaf has price \(\min(\{0\}\cup\{c_e:e\in E\})\) and \(\T\) has no edges. This minimum is nonpositive, so the sum at two endpoints is at most the edge cost.

\begin{lemma}\label{lem:expand}
A tight matching between roots exposing \(d\) roots expands to a tight matching exposing exactly \(d\) leaves. If \(d=0\), the expansion is a minimum-cost perfect matching.
\end{lemma}
\begin{proof}
If an edge enters a node, single out the child containing its endpoint. Otherwise choose a leaf to expose and single out its child. Removing this child from the cyclic order leaves a path on an even number of children. Pair them consecutively and recurse in every child. Precisely one chosen leaf survives at each exposed root. If \(d=0\), each node cut is crossed exactly once. Tightness gives cost \(\sum_i y_i\). Every perfect matching crosses each leaf cut once and each internal odd cut at least once, so \eqref{eq:slack} and the price signs give the same sum as a lower bound.
\end{proof}

\subsection{Testing and splitting the record}\label{sec:peel}
Call a set of inter-root edges independent if, for every real labeling \(\lambda_e\), root values \(p_v\) can be chosen so that \(p_u+p_v=\lambda_{uv}\). Equivalently, the columns of the unsigned incidence matrix are independent. We can test this without elimination.

\begin{lemma}\label{lem:record}
Independence is equivalent to the component condition above. On success the roots split into a set \(A\) and a family \(\D\) of disjoint singletons and odd cycles. Deleting \(A\) leaves exactly the components in \(\D\). The vertices of \(A\) admit an assignment to distinct neighboring components. In particular
\begin{equation}\label{eq:deficit}
 d=|\D|-|A|.
\end{equation}
\end{lemma}
\begin{proof}
Repeatedly remove the edge \(uv\) of a degree-one vertex \(u\). Restore its equation in reverse order by setting \(p_u=\lambda_{uv}-p_v\). Each remaining nonisolated vertex has degree at least two. If some degree exceeds two, its component has more edges than vertices and cannot be independent. Otherwise walk around each remaining cycle. An even cycle requires the alternating sum of its labels to vanish, whereas an odd cycle uniquely determines \(2p_u\) after one lap. This proves both the test and the characterization.

Build \(A\), initially empty, on the same pass. When removing \(uv\) at the leaf \(u\), do nothing if either endpoint is already in \(A\). Otherwise put \(v\) in \(A\) and reserve \(u\) as its partner. A reserved vertex has no remaining incident edge. For each surviving odd cycle meeting \(A\), start at such a meeting point, traverse the edges in order and apply the same rule. The starting vertex lies in \(A\), so a vertex reserved as a partner will have no further use on the unprocessed path. Keep precisely the odd cycles disjoint from \(A\). All other vertices outside \(A\) become singletons, and the reserved edges provide the required assignment.

Fully covering an odd component uses at least one edge from \(A\). Thus every matching leaves at least \(|\D|-|A|\) vertices exposed. Conversely, take an assignment of \(A\) and cover each component internally except for its assigned endpoint, or any one vertex if the component is unused. This achieves equality.
\end{proof}

For example, a component consisting of a single edge puts one endpoint in \(A\) and the other in a singleton. The latter is covered in every maximum matching. Thus membership in \(\D\) alone says nothing about whether a vertex can be exposed. The next inequalities express the freedom we need. The implementation stores degrees, information on surviving edge identifiers and the location of a leaf in trees. Insertions, removals and cycle traversal cost \(O(h+1)\) per endpoint at depth \(h\). For \(s\) record edges, the bound on \code{Peel.P.compute} is \(11400(h+1)s+320\).

\subsection{When marks fit simultaneously}\label{sec:marks}
Give root \(v\) an integer number \(t_v\) of marks with \(0\le t_v\le2|v|-1\), taking \(t_v=0\) on \(A\). Write \(t(U)=\sum_{v\in U}t_v\), summing over the union when \(U\) is a family of components. Write \(\Nbh(S)\) for the components adjacent to \(S\subseteq A\). During a phase require
\begin{equation}\label{eq:room}
    t(J)+L|S|\le L|J|
    \qquad(S\subseteq A,\ \Nbh(S)\subseteq J\subseteq\D).
\end{equation}
With no marks this follows from the assignment in Lemma~\ref{lem:record}.

\begin{lemma}\label{lem:room}
Under \eqref{eq:room}, for each \(H\subseteq\D\) there is an assignment of \(A\) leaving at least \(t(H)/L\) components of \(H\) unused.
\end{lemma}
\begin{proof}
Make \(L\) copies of each member of \(A\) and \(L-t(j)\) copies of component \(j\). The latter number is nonnegative by taking \(S=\varnothing\). Project any left subset onto its original vertices \(S\). Its size is at most \(L|S|\), and its neighbors number at least this much by \eqref{eq:room} with \(J=\Nbh(S)\). Hall's theorem gives an assignment. Identifying copies produces a bipartite multigraph of left degree \(L\) and right degrees at most \(L\).

Equalize the side sizes and pair missing degrees on opposite sides to obtain an \(L\)-regular graph. Counting edges proves Hall's condition, so we can remove perfect matchings successively to partition the edges into \(L\) classes. Removing added edges and vertices gives \(L\) assignments of the original \(A\). Component \(j\) is unused in at least \(t(j)\) classes. Allocate a distinct such class to each mark of \(j\) and expose its indicated root. Averaging over \(H\) proves the claim. This is an existence argument. The program never makes the copies.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, dot/.style={circle,fill=Ink,minimum size=5pt,inner sep=0pt},
 member/.style={circle,draw=MainLine,fill=Pale,minimum size=17pt,text=MainLine,inner sep=0pt},
 txt/.style={font=\small,text=Ink}, emblem/.style={fill=black,rectangle,minimum size=4.5pt,inner sep=0pt}]
\foreach \i/\x in {1/0,2/2.32,3/5.1,4/6.55}{
 \node[txt] at (\x,-1.05) {$D_{\i}$};
}
\foreach \x in {0,2.32,6.55}{
 \draw[fill=Pale,draw=Hair] (\x,0) circle (.33);
}
\draw[fill=Pale,draw=Hair] (5.1,0) ellipse (.84 and .78);
\draw[Slate,line width=.85pt] (0,0)--(4.64,0)--(5.47,.46)--(5.47,-.46)--(4.64,0);
\foreach \x/\y in {0/0,2.32/0,6.55/0,4.64/0,5.47/.46,5.47/-.46} \node[dot] at (\x,\y) {};
\foreach \x/\t in {1.16/p,3.48/q} \node[member] at (\x,0) {$\t$};
\foreach \x/\y in {0/.18,2.32/.18,5.47/.625} \node[emblem] at (\x,\y) {};
\draw[Hair] (7.46,-1.15)--(7.46,1.04);
\node[anchor=west,inner sep=0pt] at (8,0) {%
\small\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{7pt}%
\begin{tabular}{ccc}
\(\boldsymbol{p}\)&\(\boldsymbol{q}\)&\kw{Unused}\\
\midrule
\(D_2\)&\(D_3\)&\(\boldsymbol{D_1},D_4\)\\
\(D_1\)&\(D_3\)&\(\boldsymbol{D_2},D_4\)\\
\(D_1\)&\(D_2\)&\(\boldsymbol{D_3},D_4\)
\end{tabular}};
\end{tikzpicture}
\caption{Three marked roots and assignments of \(A=\{p,q\}\). Here \(d=4-2=2\). Every assignment misses \(D_4\) and one further component. For \(L\ge3\) the three displayed assignments suffice to honor all three marks. When \(D_3\) is unused, the opposite edge exposes its marked vertex.}\label{fig:marks}
\end{figure}

\subsection{Selecting new marks by one transportation problem}\label{sec:selection}
Given a new decomposition and tentative marks \(u_v\), drop primes for this subsection. Put \(V_{\D}=\bigcup\D\) and discard all marks on \(A\), keeping \(u\) for the counts before any discards. On a directed arc \(i\to j\) our convention is supply equal to outflow minus inflow and price inequality \(p_i-p_j\le c_{ij}\). Apply the transportation routine of Appendix~\ref{app:transport} to this network.
\begin{itemize}
\item Each \(a\in A\) supplies \(L\) and can ship at zero cost to its neighbors. Every component demands \(L\).
\item A separate supplier for each \(v\in V_{\D}\) has \(u_v\) units and may ship to its own component at zero cost or to a common vertex \(o\) at unit cost one.
\item Vertex \(o\) supplies \(Ld-u(V_{\D})\), a demand if negative, and has zero-cost arcs to every component.
\end{itemize}
Sending every mark to \(o\), routing \(L\) along a fixed assignment and filling the unused components from \(o\) proves feasibility. In an optimal integral flow let \(t'_v\) be the amount sent to the supplier's own component. Comparing demand in \(J\) with supply from vertices \(S\) confined to \(J\) gives \eqref{eq:room}. We also obtain a cut measuring the entire loss.

\begin{lemma}\label{lem:cut}
For some \(S\subseteq A,\ \Nbh(S)\subseteq J\subseteq\D\), let \(U=A\cup\bigcup J\). The total tentative count minus the total retained count is
\begin{equation}\label{eq:loss}
       D_2 = u(U)-L(|J|-|S|).
\end{equation}
\end{lemma}
\begin{proof}
Take the vertices of \(A\) and components with optimal price at least \(p_o+1\) as \(S,J\), respectively. Zero-cost arcs give \(\Nbh(S)\subseteq J\). On positive flow the price difference equals the cost. Thus precisely the supply of \(S\) enters \(J\) from \(A\), and none enters from \(o\). A mark supplier sending anything to \(o\) has price \(p_o+1\), so its component belongs to \(J\). Outside \(J\) all component marks survive, and \(J\) retains \(L|J|-L|S|\) marks. Including the discards on \(A\) yields \eqref{eq:loss}.
\end{proof}

\section{One price update}\label{sec:update}

\subsection{Temporary contractions and a second coordinate}
Contract each odd cycle of \(\D\) to a new root of price zero, leaving singletons and vertices of \(A\) alone. Write \(\B\) for the temporary roots and identify \(\D\) with a subset of \(\B\). Let \(t_B\) count the marks of the old roots in \(B\in\B\). The weights used to price an update are
\begin{equation}\label{eq:bonus}
a_B=\one\{B\text{ is new or }t_B=0\},\qquad w_B=t_B+a_B .
\end{equation}
A new root has at least three children, giving \(t_B\le 2|B|-3\). Together with the old caps this yields
\begin{equation}\label{eq:weight}
       1\le w_B\le 2|B|-1,\qquad \sum_{B\in\B} w_B\le 2N.
\end{equation}

For this trial only, prices and costs are lexicographically ordered pairs. Let \(\Rec\) be the union of old designated cycles and old record edges. Assign \(\theta_i\) to each old internal node \(i\) and \(\rho_e\) to each \(e\notin\Rec\) from distinct slots of the row. Each is independently uniform on \(\{1,\ldots,R^{40}\}\). Set the remaining \(\theta_i,\rho_e\) to zero. Node and edge indices were fixed independently of this row. Form the pairs
\begin{equation}\label{eq:perturb}
  \widehat y_i=(y_i,\theta_i),\qquad
  \widehat c_e=\left(c_e,\rho_e+\sum_{i:\ e\in\delta(i)}\theta_i\right).
\end{equation}
The second slack is \(\rho_e\), so exactly the edges of \(\Rec\) are tight as pairs. Each old internal node has positive pair price even if its original price was zero. We suppress hats in this and the next section, using comparisons and zero tests on pairs.

\subsection{External constraints and a penalty}
Edges joining different temporary roots are external. Allow increases \(b_B\ge0\) at roots and decreases \(r_i\ge0\) at all nodes, subject to \(r_i\le y_i\) at internal nodes. Let \(B(u)\) be the root of leaf \(u\) and let \(\mathcal P(u)\) be the inclusive root-to-leaf path. Solve
\begin{align}
 \max\ \Phi(b,r)&=\sum_{B\in\B}(1-w_B/L)b_B-\sum_i r_i,\label{eq:objective}\\
 z_u&=b_{B(u)}-\sum_{i\in\mathcal P(u)}r_i,\qquad
z_u+z_v\le s_{uv}\quad(uv\text{ external}).\label{eq:external}
\end{align}
Zero is feasible. The external slacks remain nonnegative by \eqref{eq:external}. Increases at a common root do not affect internal edges, so internal slacks cannot decrease. The new prices are dual feasible. The objective is at most the increase in the price sum, hence bounded above by the lower-bound argument of Lemma~\ref{lem:expand} and existence of a perfect matching. The term \(w_B/L\) penalizes increasing a root that already has many marks. It will provide capacity for leaving that root unused.

\subsection{Transportation on signed copies}\label{sec:twin}
Put a dummy parent \(\bar B\) above each root \(B\) and set \(z_{\bar B}=b_B\). Write \(\pi(i)\) for a parent and set \(r_i=z_{\pi(i)}-z_i\) at every node. The \(z\)'s are free variables with constraints
\begin{equation}\label{eq:rows}
\begin{aligned}
 -z_{\bar B}-z_{\bar B}&\le0,             & z_i-z_{\pi(i)}&\le0,\\
z_{\pi(i)}-z_i&\le y_i\quad(i\text{ internal}), & z_u+z_v&\le s_{uv}\quad(uv\text{ external}).
\end{aligned}
\end{equation}
In \(L\Phi\) the coefficient \(p_i\) is \(-w_B\) at the dummy parent and \(L(1-c(i))\) at a node with \(c(i)\) children.

\begin{lemma}\label{lem:twins}
Give variable \(z_i\) two vertices \(i^+,i^-\) with supplies \(p_i,-p_i\). For each row \(\sigma z_i+\tau z_j\le h\) with \(\sigma,\tau\in\{+1,-1\}\), insert two arcs of cost \(h\),
\begin{equation}\label{eq:arcs}
     i^\sigma\longrightarrow j^{-\tau}, \qquad j^\tau\longrightarrow i^{-\sigma}.
\end{equation}
This transportation problem is feasible. Optimal prices \(q\) yield an optimum of \eqref{eq:objective} via \(z_i=(q_{i^+}-q_{i^-})/2\).
\end{lemma}
\begin{proof}
With \(q_{i^\pm}=\pm z_i\) each price difference is the left side of its row. Conversely, adding the two price inequalities and dividing by two gives back the row. The supply-price product sums to \(2L\Phi\). The duplicate arcs in the first row receive distinct identifiers.

All arc costs are lexicographically nonnegative. If a set with no outgoing arc had positive net supply, starting at zero prices we could increase the first prices of that set without limit, contradicting boundedness. Split positive supplies into units and connect each unit to every reachable demand unit in a bipartite graph. The vertices reachable from any subset of positive units have no outgoing arc, so their demand is at least the size of that subset. Hall's theorem pairs units that can then be routed on paths. This proves integral feasibility and allows application of the transportation theorem of Appendix~\ref{app:transport}.
\end{proof}

\subsection{Inequalities certified by the flow}
Divide the sum of the two optimal integral arc flows of each row by \(2L\) to obtain its multiplier. Denote an external edge multiplier by \(x_e\) and the sum on external edges with one endpoint in node \(i\) by \(X_i\). Externality is still measured using temporary roots. In particular \(2Lx_e\) is a nonnegative integer. Conservation makes the weighted sum of left sides identically \(\Phi\), and the weighted sum of right sides equals its optimum. A row with positive multiplier is thus tight at every optimum. Indeed the products of multipliers and slacks are lexicographically nonnegative and sum to zero.

Denote the multipliers of \(-2b_B\le0\), \(-r_i\le0\) and \(r_i\le y_i\) by \(\alpha_B,\beta_i,\gamma_i\), respectively, taking \(\gamma_i=0\) at a leaf. Comparing coefficients of \(b_B,r_i\) gives
\[
 X_B-2\alpha_B=1-w_B/L,\qquad -X_i-\beta_i+\gamma_i=-1 .
\]
It follows that
\begin{equation}\label{eq:loads}
\begin{aligned}
 &X_B\ge1-w_B/L,       & b_B>0&\ \Longrightarrow\ X_B=1-w_B/L,\\
 &r_i>0\ \Longrightarrow\ X_i\ge1, &
i\text{ a leaf or }r_i<y_i &\ \Longrightarrow\ X_i\le1 .
\end{aligned}
\end{equation}
Every external edge with \(x_e>0\) is tight after the update.

\subsection{Moving decreases upward to protect internal cycles}\label{sec:push}
If \(b_B>0\), every \(r_i\) below or at \(B\) is zero. Otherwise reducing both \(b_B\) and \(r_i\) by the same positive amount would never increase a leaf's net increment and would improve the objective by \(w_B/L\) times the amount. Now keep \(b\) fixed and redistribute decreases. Let \(S_i\) sum the original \(r\)'s in the subtree including \(i\), and \(g_i\) sum \(y_j-r_j\) over the strict ancestors of \(i\). Only upward and downward scans are needed for
\begin{equation}\label{eq:push}
   R_i=\pos{S_i-g_i},\qquad
   \widetilde r_i=
   \begin{cases}
   R_i & (i\text{ a leaf}),\\
   \min(y_i,R_i)&(i\text{ internal}).
   \end{cases}
\end{equation}

\begin{lemma}\label{lem:push}
Formula \eqref{eq:push} preserves optimality. All strict descendants of an internal node with positive updated price keep their original prices.
\end{lemma}
\begin{proof}
Each child \(j\) of \(i\) satisfies \(g_j=g_i+y_i-r_i\ge0\). For nonnegative \(a_j,g\), the inequality \(\sum_j(a_j-g)_+\le(\sum_j a_j-g)_+\) gives
\[
   \sum_{j:\ \pi(j)=i} R_j
   \le (S_i-g_i-y_i)_+
   =R_i-\widetilde r_i .
\]
Induction bounds the new subtree total by \(R_i\), so the total decrease cannot grow.

On a root-to-leaf path take the first internal node \(i\) with \(\widetilde r_i<y_i\), or the leaf if there is none. Its ancestors have saturated their caps and hence decreased by \(g_i\) more in total than before. At \(i\) we use \(R_i\), with \(g_i+R_i\ge S_i\). Thus every path's total decrease is at least its former value. External constraints are preserved and the objective cannot get worse, so the new solution is optimal. If \(\widetilde r_i<y_i\), the displayed bound forces every child remainder \(R_j\) to vanish. An increased root already has no decreases below it.
\end{proof}

Use \(r\) henceforth for the redistributed values. The same multipliers apply. Update the prices and open every internal node whose pair price is zero. Each surviving designated cycle stays tight since prices below its branching node are unchanged. By \eqref{eq:loads} each new root receives at most one unit of external load. Collect all pair-tight edges joining distinct new roots in \(\T'\) and apply Lemma~\ref{lem:record}. Reject the trial on failure. On success select marks as in the next section and store the forest, designated cycles, record, marks and first prices. Keep even nodes retained solely because their second coordinate was positive. Projection to the first coordinate preserves dual feasibility and all recorded equalities.

\begin{algo}{Algorithm 2 \quad A trial using one random row (Algorithm 1, line 5)}
\algline{1}{Temporarily contract odd cycles of \(\D\). Compute \(w_B\) in \eqref{eq:bonus} and the pairs in \eqref{eq:perturb}.}
\algline{2}{Convert \eqref{eq:rows} to arcs by \eqref{eq:arcs} and solve transportation. Read \(b,r\) from price differences and \(2Lx_e\) from flow sums.}
\algline{3}{Redistribute decreases by \eqref{eq:push}. Add \(b_B\) at each root and subtract \(\widetilde r_i\) at each node.}
\algline{4}{Put increasing roots in \(P\). Of the others, put those receiving at least \(2L\) in total \(2Lx_e\) from \(P\) in \(Q\), and the rest in \(Z\).}
\algline{5}{Open zero-price nonleaves and build \(\T'\). Return rejection if the test in Lemma~\ref{lem:record} fails.}
\algline{6}{Offer \(w_B\) marks on members of \(P\), zero inside \(Q\), and the old counts at the old roots inside \(Z\).}
\algline{7}{Solve the mark selection problem of Section~\ref{sec:selection} on the new decomposition. Return \(d'\) and the updated state, projecting prices to first coordinates.}
\end{algo}

\section{Halving the deficiency}\label{sec:progress}
Consider one successful update in a fixed phase. Write \(A,\D\) and \(A',\D'\) for the old and new decompositions, \(d,d'\) for their deficiencies, and \(t_*,t'_*\) for total marks before and after the update, counted before a possible phase reset. Our goal for the number \(I\) of additions is
\begin{equation}\label{eq:progress}
 d'\le d,\qquad t_*+I\le t'_*+L(d-d'),\qquad 8I>k .
\end{equation}
The second inequality limits losses. The third forces additions. The two arguments may use different assignments.

\subsection{Load from increasing roots}
Set \(P=\{B\in\B:b_B>0\}\). Among roots outside \(P\), put in \(Q\) those receiving at least one unit of external multiplier \(x\) from \(P\). Put the rest in \(Z\). An old recorded external edge incident to \(P\) must have a positive decrease on its opposite path. Otherwise its tight constraint would be violated.

In any root with a decrease, designate all nodes having positive decrease and no strict descendant with positive decrease. These disjoint parts each receive at least one unit by \eqref{eq:loads}. An external edge ending in such a part sees a strict decrease on this side. Since an edge with positive \(x_e\) is tight after the update, it needs an increase on the opposite side. Hence all positive load on a designated part comes from \(P\). In particular any root with a decrease belongs to \(Q\), and \(Z\) is unchanged. For each root in \(Q\) with no decrease, designate the whole root as one part. Let \(j_B\ge1\) count the parts in \(B\in Q\).

\begin{lemma}\label{lem:parts}
Every designated part can receive a tight edge from a distinct member of \(P\). For any specified \(H\subseteq P\), the assignment can leave at least \(\sum_{B\in H}w_B/L\) members of \(H\) unused. The new roots inside each \(B\in Q\) can then be covered with at most \(j_B-1\) exceptions.
\end{lemma}
\begin{proof}
Use the parts on the left and \(P\) on the right, with adjacencies given by positive \(x_e\). Each left vertex receives at least one unit. The entire load at a right vertex \(B\) is \(1-w_B/L\). Thus for any left subset \(S\) whose neighbors are confined to \(J\subseteq P\),
\[
 L|S|\le \sum_{B\in J}(L-w_B).
\]
Apply Lemma~\ref{lem:room} with counts \(w_B\) to obtain the first two assertions.

Strictly inside a designated part there is no decrease. Even if the part opens, its cycle can accept the entering edge and pair the remaining children. All strict ancestors of a part open by Lemma~\ref{lem:push}. Suppose \(h\ge1\) children of such an ancestor contain parts. Omit one of these children, pair around the designated cycle and remove pairs incident to any of the other \(h-1\) children. An edge between unaffected branches stays tight because neither endpoint path decreased below its common ancestor, whose price does not enter the edge constraint. At most \(h-1\) further roots are exposed at this level. If the affected children contain \(j_1,\ldots,j_h\) parts, induction gives \((h-1)+\sum_{\ell=1}^h(j_\ell-1)=\sum_\ell j_\ell-1\) exceptions.
\end{proof}

\subsection{An upper bound on lost marks}
Members of \(P\) remain roots and receive \(w_B\) tentative marks. Delete old marks in \(Q\) and retain the old marks in \(Z\). Any newly contracted root of \(Z\) immediately reopens at price zero, so its old roots reappear. The tentative marks satisfy the individual caps, and
\[
      I=\sum_{B\in P} a_B,\qquad D_1=\sum_{B\in Q}t_B,\qquad
      \sum_v u_v=t_*+I-D_1 .
\]
Run the selection of Section~\ref{sec:selection} on the new decomposition, losing a further \(D_2\) marks.

\begin{lemma}\label{lem:saved}
 \(d'\le d\) and \(D_1+D_2\le L(d-d')\).
\end{lemma}
\begin{proof}
Fix the cut \(S\subseteq A'\), \(J\subseteq\D'\) from Lemma~\ref{lem:cut} and put \(U=A'\cup\bigcup J\). We construct a matching exposing many vertices of \(U\).

From the old \(\D\) select the components in \(Q\), together with those in \(Z\) having an old mark in \(U\). Apply Lemma~\ref{lem:room} to this set. Let \(f,z\) count the unused components of the two kinds. In each of the second kind choose a vertex of \(U\) to expose. With \(Z^*\) denoting the new roots inside \(Z\), this gives
\begin{equation}\label{eq:fz}
        L(f+z)\ge D_1+u(U\cap Z^*).
\end{equation}

View the old assignment as a matching on temporary roots and keep only the edges within \(Z\). All \(a\) removed edges meet \(Q\), so \(a\le |Q|-f\). Apply Lemma~\ref{lem:parts} with \(H=U\cap P\) and attach the designated parts. The number \(p_U\) of unused members of \(H\) satisfies \(Lp_U\ge u(U\cap P)\). In \(Z\), expand the surviving edges and unused components of the old assignment. Every edge used belongs to \(\T'\). Subtract one temporary vertex per member of \(Q\), subtract the members of \(P\) attached to parts, then add back the internal exceptions. The resulting deficiency \(d_0\) satisfies
\begin{equation}\label{eq:d0}
 d'\le d_0\le d+2a-|Q|-\sum_{B\in Q}j_B+\sum_{B\in Q}(j_B-1)
       \le d-2f .
\end{equation}

Components of \(\D'\setminus J\) have external neighbors only in \(A'\setminus S\). Thus at least \(|\D'\setminus J|-|A'\setminus S|=d'-(|J|-|S|)\) exposures must lie outside \(U\). The \(z+p_U\) exposures secured above lie inside \(U\), so
\[
 z+p_U\le d_0-d'+|J|-|S|.
\]
Tentative marks lie only in \(P\) and \(Z^*\). Combining \eqref{eq:loss}, \eqref{eq:fz} and \eqref{eq:d0} gives
\[
 D_1+D_2\le L(f+z+p_U-|J|+|S|)\le L(f+d_0-d')\le L(d-d').
\]
This proves the first two inequalities in \eqref{eq:progress}.
\end{proof}

\subsection{A lower bound on additions}
Maintain one more invariant on the marks at the start of a trial. If \(H\subseteq\D\) consists of marked singleton components, some assignment of \(A\) leaves at most \(2N/L\) of \(H\) unused. Initially \(H=\varnothing\) in each phase. A singleton here is one vertex of the record and can be an internal forest node.

\begin{lemma}\label{lem:first}
For any old assignment leaving \(p\) members of \(P\) unused, \(d\le2p+2N/L\).
\end{lemma}
\begin{proof}
By \eqref{eq:weight} and \eqref{eq:loads}, at least \(|F_0|-2N/L\) units of external load enter \(F_0=\D\setminus P\). If the other end is also outside \(P\), neither endpoint contribution increased. An edge of positive load is tight after the update and hence was tight as a pair before it. It cannot join distinct old components directly, so its other end is in \(A\).

Suppose that end belongs to \(A\cap Q\). If it has a decrease, every leaf path there has a positive decrease, since the root is a leaf or an old internal node. Indeed the root itself decreased, or a descendant decreased and the formerly positive root had to open. All positive load must then come from \(P\). If it has no decrease, load from \(P\) already fills its unit capacity. Thus the contribution to \(F_0\) from outside \(P\) is at most \(|A\cap Z|\).

All of \(P\) sends at most \(|P|\). The assigned partners of the covered members of \(P\) are distinct members of \(Q\), each receiving at least one unit from \(P\). A partner in \(F_0\) requires its mate to belong to \(A\). Hence at least \(|P|-p-|A\cap P|\) units must go outside \(F_0\). Also, the covered members of \(\D\cap P\) need distinct partners in \(A\cap Q\). We have obtained
\[
   |F_0|-2N/L\le |A\cap Z|+p+|A\cap P|,
   \qquad |\D\cap P|\le p+|A\cap Q|.
\]
Add and subtract \(|A|\) to conclude.
\end{proof}

\begin{lemma}\label{lem:second}
The new marks admit an assignment missing at most \(2N/L\) marked singletons.
\end{lemma}
\begin{proof}
Let \(H'\) be the new marked singletons and take any \(J\subseteq H'\). As a vertex set of \(\T'\), \(J\) is independent and all its neighbors are in \(A'\). For each immediately reopened new root \(U\in Z\), let \(J_U\) be the children in \(J\), and call the remainder \(J_0\). There are no marks in \(Q\), and \(A\) held no old marks. Thus \(J_0\) consists of increased roots or unchanged old singletons of \(\D\). By \eqref{eq:loads}, \(J_0\) sends at least \(|J_0|-2N/L\) to its neighbors, each of which now has capacity one.

If \(J_U\ne\varnothing\), it has at least \(|J_U|+1\) neighbors on the odd cycle of \(U\). Indeed, even after removing any one such neighbor, a perfect matching on the remaining path needs a distinct neighbor for each vertex of \(J_U\). Positive load from \(J_0\) to \(U\) can come only from \(P\), since two different unchanged old components have no old pair-tight external edge between them. This load is less than one by \(U\in Z\). Even after charging \(J_0\), at least \(|J_U|\) units of neighbor capacity remain inside \(U\). The different \(U\)'s are disjoint, whence
\begin{equation}\label{eq:hall}
      |\Nbh_{\T'}(J)|\ge |J|-2N/L .
\end{equation}
Add \(\floor{2N/L}\) common dummy neighbors to \(H'\), apply Hall's theorem and remove the dummies. Extend the resulting matching on \(A',\D'\) by augmenting paths. Until it is maximum, the symmetric difference with a larger matching supplies an augmenting path. Flipping it preserves every covered component. Lemma~\ref{lem:record} guarantees saturation of \(A'\).
\end{proof}

Apply Lemma~\ref{lem:first} to the old assignment supplied by Lemma~\ref{lem:second}, using any assignment on the first trial of a phase. An exposed root in \(P\) fails to gain a mark only if it is an already marked old singleton. Since \(2d>k\) and \(Lk\ge64N\),
\begin{equation}\label{eq:gain}
       I\ge p-2N/L \ge d/2-3N/L > k/8 .
\end{equation}
This completes \eqref{eq:progress}.

\subsection{Summing the phases}
\begin{proposition}\label{prop:fuel}
There are at most \(\floor{1072N/(\floor{\sqrt N}+1)}\) successes. Thus \(F\) rows in \eqref{eq:table} suffice to reach rejection or \(k^2\le N\).
\end{proposition}
\begin{proof}
Sum \eqref{eq:progress} over any sequence of successes within one phase. Initially there are no marks and at most \(2N\) remain before a reset. Total deficiency drop is at most \(k\), and \(Lk\le64N+k\le65N\). Thus at most \(67N\) additions occur, giving at most \(536N/k\) successes. Each following starting value is at most half its predecessor and each active phase has \(k\ge\floor{\sqrt N}+1\). Sum the reciprocals backwards from the last active phase using a geometric series of ratio \(1/2\). A rejection ends all trials, so one extra row suffices.
\end{proof}

\lead{A single integer for the loop}In Lean the same estimate is encoded by \code{Phase.progress}. For \(k^2>N\) it is
\[
                  \floor{\frac{1056N+8t_*-8Ld}{k}} .
\]
The numerator lies between \(536N\) and \(1072N\), and increases by more than \(k\) before any reset by \eqref{eq:progress}. When another phase is active, a reset at least halves the denominator, compensating even for a drop of the numerator from its upper to its lower bound. For \(k^2\le N\) use the constant \(F-1\). Thus the value increases by at least one at every success and never exceeds \(F-1\).

\lead{One trial on Figure~\ref{fig:triangles}}
Feed the six vertices directly to Algorithm 1, so \(k=d=6\) and \(L=64\). Consider a row with \(\rho_e=2\) on every edge. Setting \(b=(0,1),r=0\) at every leaf makes all six triangle edges tight. Give each triangle edge multiplier \((1-1/64)/2\) and the bridge zero. Every vertex receives \(1-1/64\). With multiplier \(1/64\) on each lower bound \(r_i\ge0\), the weighted constraints certify optimality. Positive multipliers force the six tight equalities and \(r_i=0\), and each odd cycle determines \(b\) uniquely. The new record consists of two triangles, with \(d'=2\). After the reset \(k^2=4\le6\), so one final augmentation uses the bridge.

\section{Probability of a failed test}\label{sec:isolation}

Fix any state just before a trial. Its random row \(x\) determines the set of surviving nodes and the set \(\T'\) of tight inter-root edges after the update. Call this pair the observation \(\mathcal O(x)\), defined even if the test fails. We need not identify in advance which random coordinate will explain a failure.

\subsection{Varying a single random coordinate}\label{sec:slopes}

A transportation problem need not have unique optimal prices. The routine in Appendix~\ref{app:transport} returns the componentwise greatest feasible prices among those that are nonpositive and tight on the positive arcs of an optimal flow. Call them canonical prices. They are independent of the optimal flow chosen. They can be obtained by a second transportation problem, sending one unit from every vertex to a common sink on the original arcs, reversed positive arcs and zero-cost exits to that sink.

\begin{lemma}\label{lem:few}
With all other coordinates fixed, varying \(u\in\{1,\ldots,R^{40}\}\) produces at most \(R^{25}\) observations.
\end{lemma}
\begin{proof}
Call a pair affine when the first coordinate is constant and the second is affine in \(u\). By \eqref{eq:perturb} and \eqref{eq:rows}, costs in the signed transportation problem are affine with slopes zero or one. In an external row the right side is the slack, so the randomness of old internal prices cancels. The arc list, supplies and objective coefficients are fixed.

\lead{Two transportation problems}
If a problem of size \(q\) has at most \(q\) arcs, integral flow at most \(q^2\) per arc and cost slopes in \(\{0,\pm1\}\), then its total cost slope is an integer of magnitude at most \(q^3\). Appendix~\ref{app:transport} shows that an optimum obeying this flow bound exists. Choose one such optimum at each \(u\) and group the parameters by total slope. Costs of two selected flows in the same class differ by a constant. Since each is optimal somewhere, that constant is zero. A common optimum can therefore be fixed on the entire class.

Use this common flow to fix the residual graph in a first class. The cost slopes of its second transportation problem again lie in \(\{0,\pm1\}\), so refine by total slope once more. On each subclass we can also fix a second optimal flow. Every vertex reaches the sink on its positive arcs. Otherwise the set of vertices unable to do so has positive net supply and no positive flow leaving it. The sink has price zero. Following tight equalities on positive arcs gives affine prices, and hence affine \(z,b,r,S_i,g_i\).

\lead{Counting comparisons}
Take \(q=2\cdot128(M+N+2)\) for the first problem. The second size \(3q+1\) is still at most \(R\). Each slope classification has at most \(2R^3+1\le R^4\) classes. Also, \(a\) comparisons of affine pairs realize at most \(2a+1\) joint sign patterns. Each comparison changes at most twice in the ordered domain, allowing a separate equality case. Restricting to any subset of the domain preserves the bound.

Let \(s\le2N\) be the number of nodes. The positive part and minimum in \eqref{eq:push} cost two successive factors of \(2s+1\). Testing zero prices and tight edges costs at most a further factor \((2s+1)(2M+1)\). Slacks can be tested before opening zero-price nodes, and the set of survivors determines the new roots. The number of observations is therefore at most
\[
     R^4 R^4(2s+1)^3(2M+1)\le R^{12}\le R^{25}.
\]
No classification by slope or enumeration of optimal flows is performed by the algorithm.
\end{proof}

\subsection{A failed observation pins down a coordinate}
Fix an observation. Let \(V\) be the real vector space of edge labels on \(\T'\) representable as \(p_u+p_v\) on its new roots. By Lemma~\ref{lem:record} rejection means \(V\ne\R^{\T'}\). Write \(\mathcal A\) for the old internal nodes opened in this trial. Comparing the new tight equalities with the initial second slacks gives the following element of \(V\),
\begin{equation}\label{eq:pin}
     \left(\rho_e+\sum_{i\in\mathcal A}\theta_i\one_{\delta(i)}(e)\right)_{e\in\T'}\in V .
\end{equation}
Deleted nodes lose their old prices, and strict descendants of surviving roots are unchanged. A temporary node created and then opened has zero price at both ends of the trial. What remains is the sum of the changes of second prices at the two new roots.

\begin{lemma}\label{lem:critical}
On rejection there is a coordinate whose value is unique given the other coordinates and the observation.
\end{lemma}
\begin{proof}
We show that \(V\), the unit vectors for \(\T'\setminus\Rec\) and the cut indicators for \(\mathcal A\) together span the entire space.

Take arbitrary labels on \(\T'\) and extend by zero to \(\Rec\setminus\T'\). On \(\Rec\) we can represent the labels as sums of auxiliary real values at the old nodes whose cuts the edge crosses. Process designated cycles from the bottom up. Subtract the known contributions of descendants and solve the adjacent-sum equations on the odd cycle for the values at its children. Higher nodes do not contribute on these internal edges. Finally solve the inter-root equations by independence of the old record. Give newly created temporary roots auxiliary value zero.

Each surviving designated edge lies inside a new root and thus has extended label zero. No opened node separates its endpoints. On an odd cycle zero adjacent sums force all values to vanish. Applying this from the bottom up shows that all strict descendants of new roots have zero auxiliary values. Consequently the labels on \(\T'\cap\Rec\) are sums of endpoint values at new roots and a linear combination of cut indicators of opened old nodes. Correct any discrepancy on \(\T'\setminus\Rec\) with unit vectors.

On failure \(V\) is proper, so at least one added vector lies outside \(V\). Its coefficient in \eqref{eq:pin} is a single independent random coordinate. If two distinct values of that coordinate produced the same observation with the others fixed, subtraction in \eqref{eq:pin} would put a nonzero multiple of that vector in \(V\).
\end{proof}

\begin{proposition}\label{prop:rare}
Conditional on any fixed past rows, an active trial is rejected with probability at most \(R^{-14}\).
\end{proposition}
\begin{proof}
Fix one slot and all other values. Whenever the observation uniquely determines that slot, distinct values need distinct observations. Lemma~\ref{lem:few} allows at most \(R^{25}\) such values. There are \(D\le R\) slots and \(R^{40}\) equiprobable values per slot. By Lemma~\ref{lem:critical} rejection is contained in the union of these events, giving \(R\cdot R^{25}/R^{40}=R^{-14}\).
\end{proof}

\lead{An actual rejection}
Run Algorithm 1 on a four-cycle \(0,1,2,3,0\) with zero costs. Initially \(L=64\). Consider a row in which all four edges have \(\rho_e=2\). Taking \(b=(0,1),r=0\) at each vertex makes all four edges tight. As in the example at the end of Section~\ref{sec:progress}, \(x_e=(1-1/64)/2\) gives a positive optimal multiplier on each edge, so every optimum makes all the edges tight. This time the record is an even cycle and the test fails. Indeed, the alternating sum of the four tight equalities gives
\[
                    \rho_{01}+\rho_{23}=\rho_{12}+\rho_{30}.
\]
Fixing three values determines the fourth. The specified four values occur with probability \(R^{-160}>0\). Algorithm 1 keeps the empty record and performs two augmentations, obtaining a perfect matching of cost zero. The probability estimate controls the cost of these extra searches.

\section{Termination, correctness and total cost}\label{sec:bounds}
\subsection{Cost of a trial}\label{sec:local}
Put \(Q=128(M+N+2)\) and write \(h=\code{Directed.level}(H,6Q)\) for the depth of the tables, where the constant \(H\) will depend on \(\eps\). The depth satisfies
\begin{equation}\label{eq:depth}
       H\le h,\qquad 4(18Q+1)\le2^h\le 800000\cdot 2^H(6Q+1).
\end{equation}
For fixed \(H\), \eqref{eq:normal} gives \(2^h=O_H(M+1)\) and \(h=O_H(\log(N+2))\).

\lead{Edge and forest scans}
Nodes and edges receive bounded indices, and the children and designated cycle of each node are stored as lists. The total number of children is at most the number of nodes. Downward scans compute the root and price path sum of each leaf. Upward scans compute subtree sums. For external edges use the two endpoint path sums. Internal slacks cannot decrease, so only old designated edges and temporarily contracted cycle edges can become pair-tight internal candidates for the new record. The cycle owning such an edge gives its lowest common ancestor. Subtract twice the cumulative decrease at that ancestor from the sum of cumulative decreases at the two endpoints to obtain the slack increase. There is no ancestor search per edge. Testing the record, accumulating marks and summing flow at vertices require a constant number of scans with a constant number of table accesses of depth \(O(h+1)\) per entry.

\lead{Transportation}
There are \(O(M+N)\) variables and arcs in the signed problem. The sum of absolute coefficients on dummy and ordinary nodes is
\[
       \sum_{B\in\B} w_B + L(2N-|\B|)=O(N^2).
\]
This follows by summing child counts and using \(L\le65N\). Even recording the supply terms separately, the sum of positive terms is \(O(N^2)\). The mark problem has \(O(N)\) vertices on each side, \(O(M+N)\) arcs and \(O(NL+N)\) positive supply. Appendix~\ref{app:transport} bounds the total for these routines by \(O_\eta(1+M^{1+\eta})\) for each fixed \(\eta>0\).

\lead{Final searches}
Appendix~\ref{app:search} bounds one search removing two exposures by \(O((h+1)^2 2^h)\) operations. The same bound covers setup, expansion and recovery of identifiers. These costs fit within the transportation bound for \(\eta=\eps/2\). Thus there is a common bound
\begin{equation}\label{eq:budget}
      B_h=O_\eps(1+M^{1+\eps/2})
\end{equation}
for initialization, one trial or one search. Finishing from deficiency \(d\) costs at most \((d+1)B_h\). This bounds the sum of charges of the actual syntax. The evaluator takes no \(B_h\) as input.

\subsection{Finite bit strings and averaging}\label{sec:mean}
Index rows, slots and bits from zero. With the dimensions of \eqref{eq:table}, the address of bit \((i,j,k)\) is
\[
              (iD+j)b_0+k\qquad(0\le i<F,\ 0\le j<D,\ 0\le k<b_0).
\]
This is a bijection onto the first \(FDb_0\) bits, with both sides empty if \(D=0\). Convert a slot by doublings and additions one bit at a time, then add one. Since \(2^{b_0}=R^{40}\), this gives the required uniform distribution. A list scan, integer square root and doubling compute the dimensions. Reading the table costs at most \(500(F+1)(D+1)(b_0+1)\) operations including unused rows. Even with dimension computation and row control this fits in \(O((F+1)(B_h+1))\).

The state used by a trial depends only on earlier rows. Rewriting the finite uniform average as successive row averages allows Proposition~\ref{prop:rare} to apply even when use of a row is adaptive. Let \(X_i\) indicate rejection at row \(i\), and put it equal to zero on unused rows. Since \(N\le R\),
\[
      \E[NX_i\mid \text{preceding rows}]\le N R^{-14}\le1 .
\]
Without rejection Proposition~\ref{prop:fuel} gives final \(d\le\sqrt N\). With rejection \(d\le N\). The expected finishing cost is thus bounded by
\[
  B_h\left(1+\sqrt N+\sum_{i=0}^{F-1}\E[NX_i]\right)
           \le B_h(1+\sqrt N+F).
\]
No independence between adaptively chosen states is needed.

\subsection{Correctness and operation bounds}
\begin{proof}[Proof of correctness and~\eqref{eq:rates}]
Choose \(p,H\) by Appendix~\ref{app:transport} for \(\delta=\min(\eps,1/10)\). The bound in~\eqref{eq:budget} increases weakly with the exponent, so this choice works for both \(\eps\) and \(1/10\). The initial forest is feasible. Sections~\ref{sec:update} and~\ref{sec:progress} preserve all required invariants on success. Rejection retains the old state. The row scan is finite, and Appendix~\ref{app:search} reaches \(d=0\) in finitely many steps from any such state. Lemma~\ref{lem:expand} proves optimality and Section~\ref{sec:reduction} gives the two output specifications.

Using \(F=O(\sqrt N+1)\) and \eqref{eq:budget}, the cost \(T_J\) for a normalized instance satisfies
\begin{align*}
 \E T_J &= O_\eps\big((1+\sqrt N)(1+M^{1+\eps/2})\big)
           = O_\eps(1+M N^{1/2+\eps}),\\
 T_J &= O_\eps\big((1+N)(1+M^{1+\eps/2})\big)
           = O_\eps(1+M N^{1+\eps}).
\end{align*}
For nonempty instances use \(M^{\eps/2}\le N^\eps\). For the empty instance only a constant remains. Add the two normalized bounds and at most \(10900m+1600\) operations for the reductions, then apply \eqref{eq:normal} to obtain \eqref{eq:rates}. A single positive \(C_\eps\) covers all constants.

Preprocessing initializes the cells it inspects, and the normalized routines use only the specified bits. Thus the answer and time from any workspace and streams agree with those for a standard workspace and the same prefixes extended by zeros. The streams remain unchanged. The uniform average over the product of the two finite prefixes gives the claimed expectation.
\end{proof}

\subsection{A bound in terms of the edge count}
The binary representation of \(n\) may be short even when \(n\) is enormous. We therefore need a bound that survives arbitrarily many isolated vertices. On each normalized instance, \(N\le2M\) and \(M\le4m\). Set \(r=8(m+1)\). Applying the preceding argument at exponent \(1/10\) to the \emph{same} program gives
\[
       1+MN^{1+1/10}\le(M+1)r^{11/10}\le r^{21/10}.
\]
The reduction cost is \(O(m+1)\). Adding both calls and taking tenth powers yields an integer \(D_\eps>0\) such that on every tape
\begin{equation}\label{eq:tenth}
                  T^{10}\le D_\eps(m+1)^{21}.
\end{equation}
Only normalized vertex counts were bounded in terms of edge counts. The uniform exponent in~\eqref{eq:tenth} will let us use the same polynomial degrees for every \(\eps>0\).

\clearpage

\section{Strong polynomiality on rational inputs}\label{sec:bits}
There are two potential sources of growth. Different prices can acquire different denominators, and a quantity computed during one update can enter the next. We use the arithmetic invariants of~\cite{matoya,wmcode} and verify how values pass between the general-graph algorithm and the transportation routines. The proof applies to the original real-arithmetic program with rational input data.

\subsection{Which numbers are measured?}
Let \(\ell(j)\) count binary digits, with \(\ell(0)=1\). For \(q=a/b\) in lowest terms, \(b>0\), put \(\lambda(q)=1+\ell(|a|)+\ell(b)\), including one sign bit. Our input length is the sum of the field lengths
\begin{equation}\label{eq:inputbits}
 B_{\rm in}=\ell(n)+\sum_{(i,u,v,c)\in G}
       \bigl(\ell(i)+\ell(u)+\ell(v)+\lambda(c)\bigr).
\end{equation}
This counts the vertex bound once and includes every edge identifier. Field separators can be added at constant factor cost.

\lead{Numerical trace}
For arithmetic we record operands and result, for a comparison its numerical operands, for an array access its index. We include numerical literals and loop counters. Moving a reference creates no scalar. Even a trial whose proposed changes are discarded contributes its work. Write \(\tau(P,x,s)\) for the list observed on program \(P\), input \(x\) and store \(s\). This list need never be stored by the algorithm.

\lead{Example}
Suppose the inputs to a multiplication, an addition and a read are supplied by projections. Computing \(uN+v\) for \(u=2,N=6,v=4\) and using it as the read index contributes
\[
  \underbrace{2,\ 6,\ 12}_{\text{multiply}},\qquad
  \underbrace{12,\ 4,\ 16}_{\text{add}},\qquad
  \underbrace{16}_{\text{read}} .
\]
We view each integer as a rational with denominator one. The seven occurrences count for \(4+5+6+6+5+7+7=40\) bits. In particular the repeated address contributes twice.

\begin{lemma}\label{lem:numeric}
For arbitrary real weights, the numerical trace has at most \(3T\) entries. It is determined by the input and the random prefixes of Theorem~\ref{thm:main}.
\end{lemma}
\begin{proof}
Each elementary instruction emits at most three numbers per charged operation. For a sequence \(P,Q\), suppose \(\operatorname{run}(P,x,s)=((y,s'),u)\). The definition uses the concatenation
\[
       \tau(P,x,s)\ \mathbin{+\!\!+}\ \tau(Q,y,s').
\]
The two inductive bounds add, since these are precisely the two runs whose costs are charged. A branch follows the actual test result. Scans and loops use each successive state, with the loop control charge covering the countdown values. This proves the length bound by induction on the syntax.

The initial workspace may contain arbitrarily large values. Compare two runs at the addresses initialized in Section~\ref{sec:reduction}. Numbering makes the vertex maps agree on the endpoints. The pair tables then agree on every candidate pair, so both runs present identical normalized inputs to their solvers. The bit reads agree by the prefix hypothesis. The subsequent pure computation therefore has the same trace, including any rejected trial.

It remains to justify recovery. A solver returning an arbitrary identifier could cause a read from an untouched cell. By correctness on the normalized graph, every selected record belongs to that graph. Projection filters out the joining edges and looks up only identifiers previously written. The traces agree through the final scans in both reductions.
\end{proof}

We may thus prove the bit bounds with empty tables and zero records and transfer them, in order and with repetitions, to every initial workspace.

\subsection{Common denominators at nine ranks}
At proof clock \(t\) keep positive integers \(d_0\mid d_1\mid\cdots\mid d_8\). A scalar \(x\) fits rank \(i\) if
\begin{equation}\label{eq:bitsrank}
  d_i x\in\mathbb Z,\qquad
  d_i,\ |x|\le 2^{S_i(t)},\qquad S_i(t)=[2(t+1)]^{i+1}.
\end{equation}
Initially all denominators equal the product of the input denominators. Reusing the two-sided input invariant counts \(n\) twice in the initial clock \(t_0=B_{\rm in}+\ell(n)\le 2B_{\rm in}\). Every input field fits rank zero. The clock advances at most once per charged operation, and each old \(d_i\) divides its successor at that rank. Thus earlier values still fit and ranks may be raised. The denominators and clock are proof witnesses.

\lead{Arithmetic rules}
For ranks \(i,j\), addition and subtraction use \(\max(i,j)\). The common denominator already works and one tick covers a doubling in magnitude. Natural-number division uses the dividend's rank. Multiplication and field division use, respectively,
\[
      \max(i,j,1+\min(i,j)),\qquad \max(i,1+j),
\]
where \(j\) is the divisor's rank for division. To see why, multiply by \(z/d_a\) at the lower rank \(a\), raising the other operand to a rank \(h>a\). Multiply every \(d_k\) with \(k>a\) by \(d_a\). For division by a nonzero \(z/d_a\), use \(|z|\) instead. Indeed \(|z|\le 2^{2S_a(t)}\) and \(|d_a/z|\le d_a\). A zero divisor gives zero after the test. In both constructions we need the following inequality.
\[
              S_k(t)+2S_a(t)\le S_k(t+1)\qquad(k>a).
\]

For \(u=2(t+1)\), the binomial expansion gives \((u+2)^{k+1}-u^{k+1}\ge 2u^k\ge2u^{a+1}\). This pays for both the extra factor in the common denominator and the growth of the product. Refining all ranks above \(a\) by the same factor preserves the divisibility chain.

\subsection{Why the ranks stay bounded}
We assign ranks separately to the fields of a record. All entries of a table or list share the same field bounds. Both branches respect their common output bounds, and a loop body must preserve the bounds on its accumulator. In particular, repeated squaring of an accumulator would fail the product rule. Table~\ref{tab:ranks} lists bounds that suffice at the interfaces.

\begin{table}[htbp]
\centering\small
\caption{Upper bounds on ranks. Entries in each row correspond in order.}
\label{tab:ranks}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
\kw{Values} & \kw{Ranks}\\
\midrule
Saved or recovered edge \((i,u,v,c)\) & \(1,1,1,0\)\\
Price carried to the next trial, search clock, number of marks & \(1,1,2\)\\
Transport unit, normalized flow, restored flow & \(1,2,2\)\\
Internal stage index, cost, gain & \(4,3,3\)\\
Reporting forest multiplier, accumulated change, threshold & \(3,7,7\)\\
Reciprocal for a grid comparison, selected grid point & \(8,1\)\\
\bottomrule
\end{tabular*}
\end{table}

Dividing a rank-one price by two preserves rank one. Multiplying a normalized flow of rank two by a unit of rank one preserves rank two. Inside the reporting forest a correction \(y-vx\) stays at rank seven for \(x,y\) of rank seven and \(v\) of rank three. The reciprocal \(1/\max(a,1/4)\) of a clipped scale can reach rank eight. It enters comparisons in a grid search. The returned coefficient is a grid point built by halving, so this use of a reciprocal does not raise the rank on the next iteration.

\subsection{A certificate for the whole program}
\begin{lemma}\label{lem:rankproof}
For a rational input, every entry of the numerical trace fits rank eight at a single final clock \(t\le 2B_{\rm in}+T\).
\end{lemma}
\begin{proof}
For each procedure with prescribed ranks on its arguments and initial store we prove the following implication. Whenever the input bounds hold at a clock \(t_1\), there are a later clock \(t_2\) and refined denominators for which
\[
 \begin{aligned}
 t_2-t_1 &\le \text{operation count of the call},\\
 \text{each trace entry} &\text{ fits rank eight at }t_2,\\
 \text{the result and updated store} &\text{ fit their prescribed field ranks at }t_2 .
 \end{aligned}
\]
In a sequence, the first conclusion adds across the two calls. The second persists by divisibility, and the third supplies the hypothesis for the next call. The same reasoning applies to each iteration, since the bounds agree at the return to the loop head.

The recursive stages and reporting forests satisfy this implication by induction on the layers~\cite{wmcode}. When a layer is added, the child retains its field bounds. For example, a threshold of rank seven divided by the magnitude of a link multiplier of rank three can be sent to the child at rank seven. Thus the recursion depth does not count against the eight possible rank increases.

For the enclosing program, \code{GM.Bits.certified} applies the two induction results to a Lean proof generated from the actual syntax. The proof checks the scalar rules and field bounds through both reductions, trials, rejection, deterministic completion and recovery. Start the implication at \(t_0\) on empty tables and zero records. Its first two conclusions give the claim, which transfers by Lemma~\ref{lem:numeric} to every initial workspace.
\end{proof}

\subsection{From the clock to the input length}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Write \(X=\max(B_{\rm in}+1,T)\). Then \(t+1\le3X\), so \(S=S_8(t)\le6^9X^9\). Each trace entry is \(z/d_8\) with \(|z|\le2^{2S}\) and \(d_8\le2^S\). Reducing these fractions in order gives a rational list \(Z\) whose embedding is exactly the trace. With \(A=4\cdot6^9+3\), the digit bounds and \(|Z|\le3T\) give
\[
 \lambda(q)\le4S+3\le AX^9\quad(q\in Z),\qquad
       \sum_{q\in Z}\lambda(q)\le3AX^{10}.
\]
Since \(m\le B_{\rm in}\), \eqref{eq:tenth} gives \(X^{10}\le(D_\eps+1)(B_{\rm in}+1)^{21}\). Raising this to the ninth power and using \(21\cdot9\le19\cdot10\) gives \(X^9\le(D_\eps+1)(B_{\rm in}+1)^{19}\). Thus \(K_\eps=3A(D_\eps+1)\) works for all three bounds.

Finally, each output matching selects distinct input records. Pulling them back to rationals preserves the endpoints and all comparisons of total costs. Encode a \(d\)-digit unsigned field with \(d-1\) ones, a zero and its digits. Give each edge one sign bit and one continuation bit, each present list one stop bit and the perfect component one presence bit. Each list plus a bit costs at most \(2B_{\rm in}\) by~\eqref{eq:inputbits}, giving \(4B_{\rm in}\) for both answers.
\end{proof}

These are bounds on exact representations. They give neither a running time in bit operations nor a guarantee for floating-point arithmetic. The gap between the expected and all-tapes bounds comes from the possible \(N/2\) augmentations after rejection. Obtaining the required structure deterministically within~\eqref{eq:budget} remains open.

\clearpage
\appendix
\begingroup
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{0pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}

\section{Transportation with integral balances and price recovery}\label{app:transport}
Each trial solves one transportation problem for prices. On passing the test it solves a second one for marks. This appendix gives the common routine. For arc \(e=ij\), write \((\partial z)_e=z_i-z_j\), so \(\partial^\top f\) is outflow minus inflow. The following result is also verified separately as \code{GM.Directed.transport}.

\begin{theorem}\label{thm:transport}
Let \(q\ge1\). Vertex indices and distinct arc identifiers lie in \(0,\ldots,q-1\), and there are at most \(q\) arcs and at most \(q\) integral supply entries. Parallel arcs are allowed and loops excluded. Let \(d\) aggregate the entries at each vertex, and let \(\lambda_e\) be real pairs. Assume that the sum of positive entries is at most \(q^2\), there is a feasible nonnegative real flow, and there is no lexicographically negative directed cycle. For every fixed \(\eta>0\), a deterministic program uses \(O_\eta(1+q^{1+\eta})\) operations to attain
\[
  \min\{\lambda^\top f:\partial^\top f=d,\ f\ge0\}
    =\max\{d^\top z:\partial z\le\lambda\}
\]
with an integral flow \(f\) and canonical prices \(z\). The minimum is over real flows.
\end{theorem}

\subsection{Existence and normalization}
Sets without outgoing arcs have nonpositive supply, so the unit Hall argument of Lemma~\ref{lem:twins} gives an integral flow. Subtracting the minimum flow on a positive directed cycle shrinks the support without increasing cost. In an acyclic flow each arc carries at most \(U=q^2\). Indeed take a topological prefix of the positive arcs up to the tail of that arc. Inflow is zero, and outflow is at most the sum of positive supplies. Thus some integer optimum exists among bounded integer flows.

For such a flow \(f\), retain all arcs and add a reverse arc with negated cost for every positive arc. A negative cycle would give a one-unit improvement. Add zero-cost exits from all vertices to a new sink \(o\), and let \(z_v\) be the shortest distance to \(o\), a minimum over finitely many simple paths. Triangle inequalities give \(\partial z\le\lambda\), and reverse arcs give equality wherever \(f_e>0\). For every feasible real flow \(g\),
\begin{equation}\label{eq:dual}
      \lambda^\top g-d^\top z=\sum_e g_e(\lambda_e-(\partial z)_e)\ge0 .
\end{equation}
Equality for \(g=f\) proves optimality over real flows. Every optimal price is tight on the positive arcs of every optimal flow. Every nonpositive optimal price is bounded above by the cost of every residual path to the sink. Since \(z\) itself is nonpositive, it is componentwise greatest. This proves uniqueness of the normalization.

\subsection{A row with two destinations for each arc}\label{app:rows}
Make a left vertex for each arc \(e=ij\) and a right vertex for each original vertex. Each row supplies \(U\) units, sending \(U-f_e\) to its tail \(i\) at cost zero and \(f_e\) to its head \(j\) at cost \(\lambda_e\). Right vertex \(v\) demands \(U\deg^+(v)-d_v\). Its receipt is
\[
       \sum_{e:\,\mathrm{tail}(e)=v}(U-f_e)+
       \sum_{e:\,\mathrm{head}(e)=v} f_e
       =U\deg^+(v)-(\partial^\top f)_v .
\]
This is a cost-preserving bijection with bounded flows. Even parallel arcs have separate rows, so the bipartite graph is simple. The program divides quantities by \(U\), starting with the balances of sending the whole row to its tail and adding \(d/U\) on the right. It never constructs \(U\) copies.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[vertex/.style={circle,inner sep=0pt,draw=Ink,minimum size=18pt,fill=white,text=Ink},
 active/.style={draw=MainLine,very thick,-{Stealth[length=2mm]}},spare/.style={draw=AltLine,dashed,thick,-{Stealth[length=2mm]}},
 text=Ink, font=\small]
\node[vertex] (v) at (0,0) {\(i\)};
\node[vertex] (u) at (3,0) {\(j\)};
\draw[active] (v)-- node[above] {\(f_e\)} node[below,text=Slate] {\(\lambda_e\)} (u);
\draw[Hair,thick,-{Stealth[length=2.5mm]}] (4.15,0)--(5.7,0);
\node[vertex,fill=Pale,draw=MainLine,minimum size=23pt] (e) at (7,0) {\(e\)};
\node[above=3pt of e] {\(U\)};
\node[vertex] (i) at (11.5,1.14) {\(i\)};
\node[vertex] (j) at (11.5,-1.14) {\(j\)};
\draw[spare] (e)--node[pos=.60,above,sloped] {\(U-f_e\)} node[pos=.60,below,sloped,text=Slate] {\(0\)} (i);
\draw[active] (e)--node[pos=.60,above,sloped] {\(f_e\)} node[pos=.60,below,sloped,text=Slate] {\(\lambda_e\)} (j);
\end{tikzpicture}
\caption{One directed arc represented as a row. Flow is shown above each arrow and unit cost below. Unused capacity returns to the tail.}\label{fig:row}
\end{figure}

Handle a cost pair in two stages. First run the filter of the next subsection on the first cost. It preserves the supports of \emph{all} integral optima for this cost and expresses the first cost on all surviving edges as vertex price differences. Thus every feasible solution on the survivors optimizes the first cost. Replace their costs by the second coordinates and find an integral solution for the same balances. This gives a lexicographic optimum. Selecting just one first-stage optimum could lose the best second coordinate.

\subsection{A filter for integral balances}\label{app:filter}
Use scalar costs \(c\) and orient bipartite edges from left to right. The parameter \(S=2^h\) bounds the number of edges plus vertices on both sides, and also the length of the balance list. We have \(U\le S^2\) and \(h\ge16\). For analysis fix any integral optimum divided by \(U\), denoted by \(x^*\), and complementary prices \(\pi^*\). With normalized balances \(b\),
\begin{equation}\label{eq:cert}
 x_e^*\in\{0\}\cup[S^{-2},1],\quad
 \partial^\top x^*=b,\quad r^*=c-\partial\pi^*\ge0,\quad (x^*)^\top r^*=0 .
\end{equation}
The first condition follows from integrality and the row sum \(U\). The others follow by the residual price argument on the bipartite graph. This certificate does not require unit demands.

\lead{Imported routines}
We use Matoya's dynamic routines~\cite{matoyaFirst,matoya} through the pinned \code{WM.Engine} and \code{WM.Near} specifications~\cite{wmcode}. They approximate a price difference and a direction detecting imbalance. On live edges put \(\|a\|_w=\sum_e w_e|a_e|\), \(g=b-\partial^\top w\), and suppose \(g\) is the divergence of a real edge vector. The routines provide implicit representations and scalars satisfying, for every \(z\),
\begin{equation}\label{eq:queries}
\begin{aligned}
   r&=c-\partial\pi,  & \|r\|_w&\le\Gamma\le K\|c-\partial z\|_w,\\
   \|\partial a\|_w&\le J,\quad J>0, & J|g^\top z|&\le K(g^\top a)\|\partial z\|_w,\quad g^\top a\ge0 .
\end{aligned}
\end{equation}
Here \(1\le K\le S\) is an approximation factor determined by the fixed parameters and depth below. While the support of \(x^*\) remains live, \eqref{eq:cert} gives \(g=\partial^\top(x^*-w)\). Initialize gains from the balance list by adding \(-1,+1\) at the endpoints of each actual edge. A change of \(w_e\) likewise changes its two endpoint gains by opposite amounts. This initialization and conservation argument are what allow general balances in the imported routines.

\lead{Update}
Initialize the scale \(t_e\) and coefficient \(w_e\) to one. Set \(A(t)=\max(1/4,t)\), \(\delta=(16K^2)^{-1}\), \(\tau=\delta/8\) and \(\mu=\delta/64\). At each query maintain
\begin{equation}\label{eq:approx}
   u_e=1/A(t_e),\qquad |u_e-w_e|\le\tau w_e,\qquad S^{-4}/2\le w_e\le5 .
\end{equation}
Stop if \(\Gamma=0\). Otherwise use the target increment
\begin{equation}\label{eq:target}
   \Delta=
   \begin{cases}
     -\mu\,\partial a/J & (g^\top a\ge\delta J),\\
     \mu r/\Gamma & (g^\top a<\delta J)
   \end{cases}
\end{equation}
For each edge reported by the dynamic routine, delete it if the new \(t_e>S^4\). Otherwise round \(1/A(t_e)\) down to the \(S^{-30}\) grid to obtain \(w_e\). Unreported changes to scales are held implicitly. Rounding uses \(O(h+1)\) binary-search steps. The addition and reporting estimates of~\cite{matoya,wmcode} preserve \eqref{eq:approx} and bound the number of reports through \(j\) updates by a constant times \(j\), depending only on the fixed parameters. Each edge uses a fixed number of accumulators. Their weighted sum grows by only \(O(\mu)\) per update, and a report removes at least a fixed fraction of \(\mu\). We allow the full error \(\|v-\Delta\|_1\le S^{-40}\) of the formal specification for the actual increment \(v\).

\begin{lemma}\label{lem:filter}
The filter stops within \(1+2^{15}K^4 S(1+7h)\) queries. Every integral optimum remains supported on the survivors, whose costs are the differences of a single price vector.
\end{lemma}
\begin{proof}
While the support of \(x^*\) survives, \eqref{eq:queries} gives \(\|\Delta\|_w\le\mu\). In the first branch \((w-x^*)^\top\Delta=\mu g^\top a/J\ge\mu\delta\). In the second take \(z=\pi^*-\pi\), \(W=\|r^*\|_w\). Then \(r=r^*+\partial z\), \(\Gamma\le KW\) and \(\|\partial z\|_w\le W+\Gamma\). Consequently
\[
   (w-x^*)^\top r=W-g^\top z\ge(1-K\delta)W-K\delta\Gamma
   \ge\Gamma/(2K).
\]
Replacing \(w\) by \(u\) loses at most \(\tau\mu\), and replacing \(\Delta\) by \(v\) loses at most \(5S^{-40}\). Also \(\sum_e u_e|v_e|\le2\mu\). Freeze deleted scales and consider the potential over all initial edges,
\[
  P(t)=\log A(t)+\frac{t-A(t)}{A(t)},\qquad
  \Psi=\sum_e\big(P(t_e)-x_e^* t_e\big).
\]
The logarithm appears only in the proof. Since \(|v_e|\le A(t_e)/2\), integrating the change of \(P'(t)=1/A(t)\) gives
\(P(t_e+v_e)-P(t_e)\ge u_ev_e-2(u_ev_e)^2\).
The increase of \(\Psi\) is therefore at least
\[
  7\mu\delta/8 -5S^{-40}-8\mu^2\ \ge\ \mu\delta/2 .
\]
Initially \(\Psi\ge-S\). By \eqref{eq:approx} and the increment bound, every scale remains at most \(5S^4\) after an update. Each summand is at most \(7h\). For negative scales use slope four of \(P\) and \(x_e^*\le1\). For nonnegative scales use \(P(t_e)\le\log(5S^4)\). If \(t_e>S^4\) on the support, then \(x_e^*t_e>S^2\) and \(\Psi\le7Sh-S^2<-S\), a contradiction. Induction keeps the support live. The run never reads \(x^*\), so the same argument applies to every integral optimum. The increase bound and \(\Psi\le7Sh\) give the query count. At termination \(\Gamma=0\) and positive coefficients imply \(c=\partial\pi\) on every surviving edge.
\end{proof}

\subsection{Binary costs leave a forest}\label{app:binary}
Once the costs are price differences it suffices to recover any integral feasible solution. Apply the binary separation of Matoya~\cite{matoya} with the present balances. Split the edge set into a forest \(F_0\), initially empty, and remaining edges \(E_0\). The key of an edge is its unique address from the left and right indices, below \(2^{2h}\).
\[
        r=h+2,\qquad t=4rh+1,\qquad B_0=8(t+1)^2 .
\]
A pass tries all pairs \(1\le a\le B_0,\ 0\le b'<B_0\). Give cost one precisely to edges of \(E_0\) whose key is \(b'\) modulo \(a\) and cost zero to all other edges. Apply Lemma~\ref{lem:filter} and remove deleted edges from both sets. Feasibility survives every test. A representation by price differences on the survivors of one test remains valid after later deletions.

Among at most \(2r\) distinct keys, a test selects any specified one alone. Each difference from the chosen key has at most \(2h\) distinct prime factors, so fewer than \(t\) primes divide any of the differences in total. There are at least \(t\) primes up to \(B_0\). Indeed, with \(a_0=4(t+1)^2\) and prime-counting function \(\pi_{\rm pr}\),
\[
  2^{a_0}\le \binom{2a_0}{a_0}
       \le (2a_0)^{\pi_{\rm pr}(2a_0)},\qquad
  t\log_2(2a_0)\le t(3+2t)\le a_0 .
\]
The lower bound uses the largest term of the binomial expansion. For the upper bound each prime power contributes at most one to the factorial valuation difference. A prime avoiding every difference supplies the desired modulus. The program scans all small moduli without testing for primality.

Contract the surviving \(F_0\) components at the end of the pass. An undirected cycle of at most \(2r\) edges of \(E_0\) after contraction would admit a test selecting just one of its edges. Prices for that test are constant within forest components. The signed sum of price differences around the cycle must be zero, yet the selected edge contributes \(\pm1\) and all others zero. This also excludes loops and parallel pairs.

With \(v\) nonisolated vertices after contraction, there are at most \(2v\) edges. In a subgraph of minimum degree three, growing a tree to depth \(r\) with the parent edge excluded either produces a repetition, hence a cycle of length at most \(2r\), or requires \(2^r>S\) vertices. We can therefore repeatedly remove a vertex of degree at most two. Now greedily move edges joining different components into \(F_0\). A maximal forest is incident to all \(v\) vertices, so at least \(v/2\) edges move. The nonforest count drops to at most \(3/4\) of its former value each pass and vanishes within \(3(h+1)\) passes.

On a forest, the balance of a leaf and the orientation of its unique edge determine the flow. Store it, add the leaf supply to its neighbor and remove the leaf. Feasibility ensures nonnegativity and the values are integral in units scaled by \(U\). Isolates have zero remaining balance. The result lies on the survivors of the original filter and is optimal for the desired cost.

\subsection{Extracting prices from the residual graph}\label{app:price}
Return to the full directed arc list and construct the residual graph and sink \(o\) described at the beginning of this appendix. Put one unit of supply at each old vertex and demand \(q\) at \(o\). Run the two-cost flow calculation again, with size \(3q+1\). Only a flow is needed on this call. Routing one unit from each vertex along a shortest path costs the sum of distances. Equation~\eqref{eq:dual} proves its optimality. Thus every positive arc of the computed optimum is tight for these distances. As in Section~\ref{sec:slopes}, every vertex reaches \(o\) on positive arcs.

Scan each positive arc \(ij\) once, joining components while storing price differences. If \(i,j\) have representatives \(I,J\) and differences \(a_i=z_i-z_I,\ a_j=z_j-z_J\), the required difference between representatives is
\[
                   z_I-z_J=\lambda_{ij}-a_i+a_j .
\]
Attach the smaller component to the larger one with the corresponding sign. Skip equal representatives. Each added ancestor at least doubles the component size at the time of the merge. A path has \(O(h+1)\) steps, each costing \(O(h+1)\) table operations. Subtract the sink offset from all final offsets to obtain the canonical prices.

\subsection{Accounting for the operations}\label{app:transport-cost}
Choose an integer \(k_0\ge1\) for the dynamic routines before seeing the input. To distinguish these parameters from the phase parameter \(k\) and the minimum depth \(H\), write
\[
 H_0=16k_0,\quad J_0=96k_0,\quad D_0=H_0J_0,\quad
 V_0=2^{5+\floor{h/D_0}},\quad K=V_0^{2H_0+2}.
\]
For sufficiently large \(h\) all conditions of the imported dynamic routines hold and \(K\le S\)~\cite{matoya,wmcode}. Up to fixed polynomial factors in \(h+2\), the bounds for initialization, one query and amortized work per report are respectively
\[
        V_0^{D_0+J_0+12+2H_0},\qquad V_0^3,\qquad
        V_0^{2J_0+12+2H_0}.
\]
These are \code{init_bound}, \code{query_bound} and \code{price_bound} in \code{WM.Near}, including the changes to the data structures. By Lemma~\ref{lem:filter}, queries and total reports are each bounded by \(K^4 S\) times a polylogarithmic factor. In powers of \(V_0\) the exponent is at most \(D_0+8H_0+8\). Multiplication by the report cost gives exponent
\[
              e_0=D_0+2J_0+10H_0+20 .
\]
Computing keys, recoloring and restoring survivors take a constant number of operations and table accesses per entry per test. Forest merging and price recovery cost \(O((h+1)^2)\) per edge, and leaf removal costs \(O(h+1)\) per edge. There are at most \(3(h+1)B_0^2\) tests, polynomial in \(h\). The total is \(O_{k_0}((h+2)^\beta V_0^{e_0})\) for a fixed \(\beta\).

Set \(p_0=4k_0\). Then \((e_0+1)p_0\le D_0(p_0+1)\). Since \(V_0^{D_0}\le 2^{5D_0}S\), the spare exponent absorbs logarithmic factors and fixed constants. For all sufficiently large \(h\), the \(p_0\)-th power of the cost is at most \(S^{p_0+1}\). Choose \(k_0\) with \(1/p_0\le\eta\) and add the required lower bound \(H\) to the depth. As in \eqref{eq:depth}, for standalone transportation we can take \(S\le800000\cdot2^H(q+1)\). The same program covers small inputs, proving Theorem~\ref{thm:transport}. In the main theorem we use \(\eta=\eps/2\) and apply the same estimate to the total cost of a trial.

\section{One augmenting search}\label{app:search}
\begin{lemma}\label{lem:finish}
Suppose a normalized instance admits a perfect matching. Given a forest satisfying \eqref{eq:slack} with tight designated cycles and a tight inter-root matching exposing \(d>0\) roots, one can reduce \(d\) by two while preserving these properties. One such search costs \(O((h+1)^2 2^h)\) operations at the depth in \eqref{eq:depth}.
\end{lemma}
Start with the matching of Lemma~\ref{lem:record}, retaining even nodes of price zero. From now on we drop the component condition on \(\T\) and apply Edmonds' search~\cite{edmondsPaths,edmondsPoly} to all input edges. The following argument proves the lemma.

\subsection{Events that change the alternating forest}
Build a second forest on the roots of the odd-set forest. Each exposed root starts a tree. Vertices at even and odd depths are outer and inner, respectively. An unmatched edge enters each inner vertex from its parent, and a matched edge leaves it for its unique child. Unreached roots are matched to one another. All tree edges are tight.

\lead{Growth}A tight edge from an outer vertex to an unreached vertex extends the tree by this edge and then by the matching edge of the latter. The two new vertices become inner and outer, in that order.

\lead{Contact}Suppose a tight edge joins distinct outer roots. In different trees, the two paths to the starts and this edge give an augmenting path. Flip the matching along it and stop. Within a tree, contract the edge and the two paths to the lowest common ancestor. This ancestor is outer since inner vertices have just one child. Both paths have even length. Make their odd cycle a new outer root of price zero. The cycle covers all its members except the ancestor, whose parent edge is inherited. Parent edges of children outside the cycle enter the new root at their original endpoints.

\lead{Expansion}If an inner nonleaf \(B\) has zero price, take the even route around its designated cycle from the child where the parent edge enters to the child where the matching edge leaves. This route has length zero if the children coincide. The internal matching omitting the exit uses the first, third and subsequent alternate edges. Insert the route with both ends inner and restore the remaining pairs as unreached (Figure~\ref{fig:open}). Removing a zero price leaves slack unchanged between the newly exposed roots.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
   base/.style={circle,minimum size=19pt,inner sep=0,thick,draw=Slate,fill=white},
   outer/.style={base,draw=MainLine,fill=Pale},inner/.style={base,draw=AltLine,fill=Shade},
   free/.style={draw=Slate,line width=.8pt},
   matched/.style={draw=MainLine,line width=2.3pt},text=Ink,font=\small]
\node[outer] (p) at (-.05,0) {\(P\)};
\node[inner,minimum size=30pt] (b) at (1.95,0) {\(B\)};
\node[outer] (q) at (3.95,0) {\(Q\)};
\draw[free] (p)--(b);
\draw[matched] (b)--(q);
\node[above=.12 of b] {\(y_B=0\)};
\draw[Slate,thick,-{Stealth[length=2.2mm]}] (4.83,0)--(6.07,0);
\begin{scope}[shift={(7,0)}]
\node[outer] (l) at (0,0) {\(P\)};
\node[inner] (a) at (1.55,0) {\(0\)};
\node[outer] (b1) at (3.1,.95) {\(1\)};
\node[inner] (c) at (4.65,0) {\(2\)};
\node[base] (d) at (4.05,-1.15) {\(3\)};
\node[base] (e) at (2.15,-1.15) {\(4\)};
\node[outer] (r) at (6.2,0) {\(Q\)};
\draw[free] (l)--(a) (b1)--(c);
\draw[matched] (a)--(b1) (c)--(r) (d)--(e);
\draw[Slate,dashed] (c)--(d) (e)--(a);
\end{scope}
\end{tikzpicture}
\caption{Opening an inner root \(B\). Thick edges are matched. Dashed cycle edges stay out of the search tree. Splice the even path from entry \(0\) to exit \(2\) into the tree and leave \(3,4\) as an unreached pair.}\label{fig:open}
\end{figure}

\lead{Changing prices}Raise all outer root prices by \(\delta\) and lower inner ones by the same amount. The candidates for \(\delta\) are the slack from outer to unreached, half the slack between distinct outer vertices, and the price of an inner nonleaf. The quantities constrained to be nonnegative decrease at rates \(1,2,1\), respectively. Every other constraint gains slack or stays fixed. A root price makes no contribution inside the root, and changes on tree edges cancel. Taking the minimum candidate preserves feasibility and the required tightness and triggers an event. With no candidates one could take arbitrary \(\delta\ge0\). There are \(d>0\) more outer than inner vertices, so the price sum would be unbounded, contrary to the lower bound in Lemma~\ref{lem:expand} and existence of a perfect matching.

\subsection{Scheduling times}
Let \(\tau\) be the total price advance and \(p_u(\tau)\) the price sum from leaf \(u\) through its current root \(B\). Give each leaf its root's status. Once outer, it stays outer even under contraction. At this transition alone set \(a_u\gets p_u(\tau)-\tau\), starting with \(a_u=p_u(0)\). Root prices can be stored as intercepts with speeds \(1,-1,0\) for outer, inner and unreached roots. Store an additional intercept \(g_B\) for each nonouter root, so that
\[
 p_u(\tau)=\begin{cases}
 a_u+\tau & \text{outer},\\
 a_u+g_B-\tau & \text{inner},\\
 a_u+g_B & \text{unreached} .
 \end{cases}
\]
At a change of status choose intercepts by continuity, passing the correction to the children on expansion. Every root added or removed at the transition has zero price at that instant.

Scan the incident edges of each newly outer leaf \(v\) once. For each nonouter \(u\), maintain
\[
 K_u=\min_{uv\in E,\ v\ \text{outer}}\{c_{uv}-a_u-a_v\}
\]
together with a minimizing edge. An empty minimum produces no appointment. Between different roots \(s_{uv}=c_{uv}-p_u-p_v\), giving three possible times.
\begin{equation}\label{eq:appointments}
\begin{array}{ll}
 \text{Reach an unreached root \(B\)} &
                \min_{u\in B}K_u-g_B ,\\
 \text{Contact of outer \(u,v\)} &
                (c_{uv}-a_u-a_v)/2 ,\\
 \text{Open an inner nonleaf \(B\)} &
                \tau+y_B(\tau) .
\end{array}
\end{equation}
Store times and actions in two binary trees. One is keyed by root and replaces arrival and opening entries as the data change. Values \(K_u\) are updated even during inner periods, so they remain available for children that become unreached on expansion. The other tree is keyed by original edge for contacts. If a minimum entry now has both ends in one root, erase it without advancing time. Outer roots never split, so this loses no valid contact. For a valid event of minimum time, advance the clock and perform the event in the same iteration.

\subsection{Ownership and subtree minima}
Choose a representative leaf bottom up. A leaf represents itself. Every nonleaf inherits the representative of a child of largest subtree size, counting all nodes. Link a child's representative to its parent's only if the representatives differ. At such a change the subtree size at least doubles, giving at most \(h+1\) hops. Store the root identifier at the end of the chain. Reading each pointer from a depth-\(h\) binary tree gives an ownership query in \(O((h+1)^2)\) operations. Contraction and expansion reconnect only representatives of immediate children.

A representative's row contains its own bid and one minimum for each representative pointing directly to it. A row is itself a binary tree, storing the better child at each branch. The minimum of the final row is the minimum for the root. A leaf change propagates up the same representative chain, repairing one path per row for \(O((h+1)^2)\) operations.

To climb the alternating forest two edges at a time, query the current owners of original endpoints of saved edges. No list of outside children needs scanning at contraction. Ascend simultaneously from the two ends of a contact, waiting on a side that reaches its start. On each side save visited vertices and paths to them with shared list tails. Stop at the first common vertex and trim the paths there. Within a tree the search stops by the time the farther side reaches the common ancestor, so total travel is at most twice the sum of the retained lengths. In different trees both paths end at their starts.

\subsection{Termination and amortized cost}
Let \(I_0\) consist of all nodes whose current root is not outer, with leaf subset \(V_0\). Write \(C_i\) for the children of \(i\), \(r\) for the number of roots and \(q\) for the number of booked contacts. At most one entry per edge identifier gives \(q\le 2^h\). Measure remaining work by
\[
  b=\sum_{i\in I_0}(1+|C_i|),\qquad
  P=4b+r,\qquad U=P+2\sum_{u\in V_0}\deg(u)+q.
\]
The total number of children is at most the number of nodes, the sum of degrees is \(2M\), and the node and edge counts are each at most \(2^h\). Thus \(U\le14\cdot2^h\).

Let \(S_1\) be the newly outer leaves, with degree sum \(a\). The number \(k_1\) of registrations to revisit is \(2\) for growth, \(j+1\) for contraction of \(j\) roots and \(j+2\) for opening a node with \(j\) children. The set \(I_0\) only shrinks and its surviving nodes have unchanged children. Always \(b-b'\ge|S_1|\). Growth turns at least one node outer. Contraction removes \(j-1\) roots. Expansion adds \(j-1\) roots but the deleted node alone removes \(j+1\) from \(b\). Thus in each case
\[
        3P'+k_1+|S_1|+1\le 3P .
\]
At most \(a\) contact entries can be added. Together with the drop in remaining degree sum this gives
\begin{equation}\label{eq:rank}
       3U'+c\le 3U,\qquad c=k_1+|S_1|+a+1 .
\end{equation}
A stale deletion satisfies the same inequality with \(c=1\) since \(q\) drops by one.

Newly outer subtrees have at most twice as many nodes as leaves. Enumerating them, scanning adjacencies, climbing the forest, repairing ownership and updating appointments together cost \(O(c(h+1)^2)\) per step. Only initial nonleaves can be opened. Each contraction removes at least two roots, and opening adds at most the original total child count over the search. Thus \(4N\) identifiers suffice for initial nodes and new contractions without reusing deleted identifiers. The final augmenting step scans the history to recover live nodes and cycles and outputs prices and the matching. This step can use \(c=2^h\).

A program state can have several mathematical forests as witnesses. In the termination proof take the least \(3U\) among them. Applying \eqref{eq:rank} at a minimizing witness gives the same inequality for the next minimum. This minimization requires no runtime computation. A loop allowance of \(42\cdot2^h+1\) therefore guarantees an augmentation. The formal bound per step including control is \(50000010(h+1)^2 c\). Including initialization and the final step, the bound for a search is
\[
             \code{Driver.fee}(h)=(44\cdot50000010)(h+1)^2 2^h .
\]
The flip newly covers just the two starts and preserves the invariants for the next search. This proves the lemma. The cost per search is \(O_H((M+N+1)\log^2(N+2))\). Both logarithms, for representative depth and table access per level, fit within \eqref{eq:budget}.\hfill\qedsymbol

\section{The Lean 4 statement and verification}\label{app:verification}
\lead{Reading the theorem}With the implicit parameter displayed, the type of \code{GM.main} in \sourcefile{GeneralMatching/Main.lean}{GeneralMatching/Main.lean} has the following form.
\[
\begin{aligned}
 &\forall\,\eps:\R,\quad 0<\eps\ \longrightarrow\
   \exists\,(p:\code{WM.Near.Plan})\,(H:\N)\,(C:\R)\,(K:\N),\\[-2pt]
 &\hspace{2em} 0<C\ \land\ 0<K\ \land\ \code{GM.StronglyPolynomial}\ \eps\ C\ K\ (\code{GM.program}\ p\ H).
\end{aligned}
\]
The field \code{execution} contains \code{GM.Guarantee} from \sourcefile{GeneralMatching/Fresh/Guarantee.lean}{Fresh/Guarantee.lean}, with correctness and both rates for real weights. The field \code{edgeBound} gives~\eqref{eq:tenth} with the enlarged constant \(K\). The syntax is in \wmfile{WeightedMatching/Code.lean}{Code.lean} and \wmfile{WeightedMatching/RAM/Code.lean}{RAM/Code.lean} of~\cite{wmcode}.

\lead{Numerical bounds}For \code{trace} see \wmfile{BitBound/Trace.lean}{BitBound/Trace.lean} and \sourcefile{GeneralMatching/Bits/Invariance.lean}{Bits/Invariance.lean}. For \code{intermediate} see \sourcefile{GeneralMatching/Bits/Certificate.lean}{Bits/Certificate.lean} and \sourcefile{GeneralMatching/Bits/Length/Measure.lean}{Bits/Length/Measure.lean}. The rational \code{output} guarantee is in \sourcefile{GeneralMatching/Bits/Length.lean}{Bits/Length.lean}.

\lead{Accounting}For a single call to \code{GM.attempt} and the budget \(B_h\) in \eqref{eq:budget}, the bounds in \sourcefile{GeneralMatching/Step/Run.lean}{Step/Run.lean} and \sourcefile{GeneralMatching/Core/Kernel.lean}{Core/Kernel.lean} read as follows, suppressing parameters \(p,h\).
\[
\begin{aligned}
 \code{stepCost}&=\code{Twin.cost}+\code{checkCost}+60000(h+1)^2 2^h+7000,\\
 \code{cleanup.fee}&=\code{Driver.fee}+33000(h+1)^2 2^h+500,\\
 B_h&=\code{stepCost}+\code{cleanup.fee}+300000(h+1)2^h+50000.
\end{aligned}
\]
The terms charge transportation, record testing, mark selection and finishing. The proof \code{local_spec} in \sourcefile{GeneralMatching/Core/Link.lean}{Core/Link.lean} feeds into \sourcefile{GeneralMatching/ScheduleBound.lean}{ScheduleBound.lean} and \sourcefile{GeneralMatching/Fresh/Bound.lean}{Fresh/Bound.lean}, giving
\[
 \begin{aligned}
   \E T_J&\le220000(\floor{\sqrt N}+1)(2B_h+1)+85000N,\\
   T_J&\le230000(N+1)(2B_h+1).
 \end{aligned}
\]
\sourcefile{GeneralMatching/Bits/Timing.lean}{Bits/Timing.lean} chooses the parameters and applies \code{Fresh.combine} to both calls.

\lead{Reproduction}The \href{https://github.com/tomabou/math/tree/c3d168765d78454c491ab5cd581886c3f1e038ca/weighted-matching}{proof snapshot at commit \code{c3d168765d78}} in \url{https://github.com/tomabou/math/tree/main/weighted-matching} pins Lean 4.24.0 and the dependencies in \code{lake-manifest.json}. The bipartite library is fixed at the revision in~\cite{wmcode}. From the project root run
\begin{quote}\ttfamily\small
bash scripts/cache.sh\\
bash scripts/verify.sh
\end{quote}
\sourcefile{Statement.lean}{Statement.lean} prints the specification. \sourcefile{Audit.lean}{Audit.lean} prints dependencies. The run of \sourcefile{Replay.lean}{Replay.lean} recorded in \sourcefile{Kernel.txt}{Kernel.txt} rechecked 27\,694 declarations from 351 local and 700 imported matching modules in a kernel environment initially free of these modules. The axioms are \code{propext}, \code{Classical.choice} and \code{Quot.sound}. Replay excludes \code{unsafe} and \code{partial} compiler declarations. See \sourcefile{docs/proof-map.md}{docs/proof-map.md} for the correspondence to the text.

\lead{Scope of verification}The evaluator counts the operations in Section~\ref{sec:cost}. The rational trace bounds measure the sizes of the numbers used by that evaluator. They give neither a count of bit operations nor a running time for a floating-point implementation. Checking the correspondence between the prose and the formal specification requires a separate review.

\lead{AI assistance}The original Hexagon record lists OpenAI ChatGPT, and the original manuscript credits OpenAI Codex for assistance with preparation. OpenAI Codex also assisted with the editorial revision, including the abstract, comparison of algorithms and reproduction instructions. Lean~4 checks the formal declarations.

\endgroup

\clearpage
\phantomsection
\pdfbookmark[1]{\refname}{references}
\begingroup
\linespread{1.0}\small
\raggedright

\endgroup

\end{document}